\documentclass[11pt,reqno]{amsart}

\usepackage[left=0.88in,right=0.88in,top=0.82in,bottom=0.82in,footskip=22pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\AtBeginEnvironment{thebibliography}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={The Ouroboros Conjecture: Competing Attractors in Base 10 Among Last-Digit Collatz Maps},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 11B83, 11Y16, 11Y55, 37P99, 60J10},
  pdfkeywords={Generalized Collatz maps, 2-adic Cantor sets, stopping times, Markov chains, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\NN}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\vd}{v_2}
\newcommand{\dr}{\Delta}
\newcommand{\fb}{f_b}
\newcommand{\tb}{T_b}
\newcommand{\cyl}{\mathcal{C}}
\newcommand{\digits}{\{1,3,5,7,9\}}
\newcommand{\lowerd}{\underline{d}}
\newcommand{\upperd}{\overline{d}}
\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{alpha_10dp}{0.4994477848}{%
  \ifstrequal{#1}{base17_image33}{370{,}871}{%
  \ifstrequal{#1}{base17_mult}{11{,}200}{%
  \ifstrequal{#1}{base17_shift}{1271}{%
  \ifstrequal{#1}{base4_checked_y}{10{,}000}{%
  \ifstrequal{#1}{beta_8dp}{0.62638214}{%
  \ifstrequal{#1}{coral_n1_30k}{187}{%
  \ifstrequal{#1}{coral_n5_30k}{29{,}813}{%
  \ifstrequal{#1}{dfa_live1_16}{1184}{%
  \ifstrequal{#1}{dfa_live_total_16}{3008}{%
  \ifstrequal{#1}{dim_e10_8dp}{0.88752982}{%
  \ifstrequal{#1}{drift_b10}{-0.134161}{%
  \ifstrequal{#1}{drift_b14}{+0.067947}{%
  \ifstrequal{#1}{drift_b2}{-1.386294}{%
  \ifstrequal{#1}{drift_b4}{-0.143841}{%
  \ifstrequal{#1}{drift_b6}{-0.849815}{%
  \ifstrequal{#1}{drift_b8}{+0.111572}{%
  \ifstrequal{#1}{gamma_6dp}{0.464958}{%
  \ifstrequal{#1}{lambda_6dp}{1.543689}{%
  \ifstrequal{#1}{n1_odd_1e3}{11}{%
  \ifstrequal{#1}{n1_odd_1e4}{34}{%
  \ifstrequal{#1}{n1_odd_1e5}{101}{%
  \ifstrequal{#1}{odd_resolved_999}{905}{%
  \ifstrequal{#1}{odd_rooted_split}{208}{%
  \ifstrequal{#1}{odd_rooted_total}{235}{%
  \ifstrequal{#1}{odd_rootless_resid}{94}{%
  \ifstrequal{#1}{odd_rootless_split}{670}{%
  \ifstrequal{#1}{odd_rootless_total}{764}{%
  \ifstrequal{#1}{odd_split_total}{878}{%
  \ifstrequal{#1}{odd_trap_only}{27}{%
  \ifstrequal{#1}{p12_b10}{495/4096}{%
  \ifstrequal{#1}{p12_b14}{5669/28{,}672}{%
  \ifstrequal{#1}{p12_b2}{0}{%
  \ifstrequal{#1}{p12_b4}{113/4096}{%
  \ifstrequal{#1}{p12_b6}{7/6144}{%
  \ifstrequal{#1}{p12_b8}{1407/8192}{%
  \ifstrequal{#1}{rho_b13}{3781/16{,}991}{%
  \ifstrequal{#1}{rho_b17}{269{,}122/417{,}911}{%
  \ifstrequal{#1}{rho_b19}{18/19}{%
  \ifstrequal{#1}{rho_b25}{0}{%
  \ifstrequal{#1}{rho_b3}{2/3}{%
  \ifstrequal{#1}{rho_b5}{0}{%
  \ifstrequal{#1}{rho_b7}{0}{%
  \ifstrequal{#1}{screen_basic_rows}{32}{%
  \ifstrequal{#1}{screen_digit_rows}{44}{%
  \ifstrequal{#1}{screen_min_k}{34{,}905}{%
  \ifstrequal{#1}{screen_min_km}{53{,}185}{%
  \ifstrequal{#1}{screen_min_m}{15{,}496}{%
  \ifstrequal{#1}{screen_survivors}{19}{%
  \ifstrequal{#1}{start7_peak}{2576}{%
  \ifstrequal{#1}{start7_steps}{40}{%
  \ifstrequal{#1}{sweep_gmp_cont}{1{,}009{,}968{,}528}{%
  \ifstrequal{#1}{sweep_longest_drop}{821{,}329{,}135{,}081{,}529}{%
  \ifstrequal{#1}{sweep_longest_start}{889{,}676{,}852{,}592{,}557}{%
  \ifstrequal{#1}{sweep_longest_steps}{11{,}074}{%
  \ifstrequal{#1}{sweep_odd_starts}{499{,}999{,}999{,}999{,}997}{%
  \ifstrequal{#1}{sweep_peak_bits}{268}{%
  \ifstrequal{#1}{sweep_windows}{10{,}000}{%
  \ifstrequal{#1}{tau_b13}{13{,}210/16{,}991}{%
  \ifstrequal{#1}{tau_b17}{148{,}789/417{,}911}{%
  \ifstrequal{#1}{tau_b19}{1/19}{%
  \ifstrequal{#1}{tau_b25}{1}{%
  \ifstrequal{#1}{tau_b3}{1/3}{%
  \ifstrequal{#1}{tau_b5}{1}{%
  \ifstrequal{#1}{tau_b7}{1/7}{%
  \ifstrequal{#1}{terras_c_den}{2{,}094{,}370}{%
  \ifstrequal{#1}{terras_c_num}{2{,}356{,}067}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{base17_image33}{three hundred seventy thousand eight hundred seventy-one}{%
  \ifstrequal{#1}{base17_mult}{eleven thousand two hundred}{%
  \ifstrequal{#1}{base17_shift}{one thousand two hundred seventy-one}{%
  \ifstrequal{#1}{base4_checked_y}{ten thousand}{%
  \ifstrequal{#1}{coral_n1_30k}{one hundred eighty-seven}{%
  \ifstrequal{#1}{coral_n5_30k}{twenty-nine thousand eight hundred thirteen}{%
  \ifstrequal{#1}{dfa_live1_16}{one thousand one hundred eighty-four}{%
  \ifstrequal{#1}{dfa_live_total_16}{three thousand eight}{%
  \ifstrequal{#1}{n1_odd_1e3}{eleven}{%
  \ifstrequal{#1}{n1_odd_1e4}{thirty-four}{%
  \ifstrequal{#1}{n1_odd_1e5}{one hundred one}{%
  \ifstrequal{#1}{odd_resolved_999}{nine hundred five}{%
  \ifstrequal{#1}{odd_rooted_split}{two hundred eight}{%
  \ifstrequal{#1}{odd_rooted_total}{two hundred thirty-five}{%
  \ifstrequal{#1}{odd_rootless_resid}{ninety-four}{%
  \ifstrequal{#1}{odd_rootless_split}{six hundred seventy}{%
  \ifstrequal{#1}{odd_rootless_total}{seven hundred sixty-four}{%
  \ifstrequal{#1}{odd_split_total}{eight hundred seventy-eight}{%
  \ifstrequal{#1}{odd_trap_only}{twenty-seven}{%
  \ifstrequal{#1}{screen_basic_rows}{thirty-two}{%
  \ifstrequal{#1}{screen_digit_rows}{forty-four}{%
  \ifstrequal{#1}{screen_min_k}{thirty-four thousand nine hundred five}{%
  \ifstrequal{#1}{screen_min_km}{fifty-three thousand one hundred eighty-five}{%
  \ifstrequal{#1}{screen_min_m}{fifteen thousand four hundred ninety-six}{%
  \ifstrequal{#1}{screen_survivors}{nineteen}{%
  \ifstrequal{#1}{start7_peak}{two thousand five hundred seventy-six}{%
  \ifstrequal{#1}{start7_steps}{forty}{%
  \ifstrequal{#1}{sweep_longest_steps}{eleven thousand seventy-four}{%
  \ifstrequal{#1}{sweep_peak_bits}{two hundred sixty-eight}{%
  \ifstrequal{#1}{sweep_windows}{ten thousand}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[The Ouroboros Conjecture and Last-Digit Collatz Maps]{The Ouroboros Conjecture: Competing Attractors in Base 10 Among Last-Digit Collatz Maps}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 24, 2026}
\subjclass[2020]{11B83, 11Y16, 11Y55, 37P99, 60J10}
\keywords{Generalized Collatz maps, $2$-adic Cantor sets, stopping times, Markov chains, Lean~4}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $15$ of $17$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only, and $1$ more is proved in Lean given a counterexample to the claim that every base-10 odd cycle has an odd member below one quadrillion; $1$ Cert Only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/the-ouroboros-conjecture}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-11-26-000008, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
For $b\ge 2$, $f_b(n)=n/2$ (even), $(n\bmod b)n+1$ (odd). Base~$4$ $\{1,3\}$-attraction equals Collatz ($n=2y+1$). Base~$10$ has infinite $1,5$-basins (odd counts $N_1,N_5$). We prove density-one descent, $p_k(10)\le 1.124953(0.996423)^k$ ($k\ge 1$), and: $0.0145X^{0.49875}\le N_1(\lfloor X\rfloor)\le CX^{0.6245}$ (real $X\ge 1$), $N_1(X)\le 2.44X^{0.626383}$ (integer $X\ge 1$), $N_5(X)>0.02134X^{13/20}$ ($N_5(X)\ge 605\cdot 10^{-6}X^{13/20}$, integer $X\ge 3$), so $N_1(X)/N_5(X)=O(X^{-0.0255})\to 0$. Odd $1$-basin $\mathbb{Z}_2$-closure dimension is $\beta\simeq 0.62638214>0.6245$. Every $a\bmod m$ ($m\ge 1$) meets $\mathcal{B}_5$ infinitely; halving tests govern $\mathcal{B}_1$, base-$b=2^tu$ ($u$ odd) ending-closure dimension $(\log u+t\log\lambda)/\log b$ ($\lambda>0,\lambda^4=\lambda^3+2$). Other cycles have $>8$ odd terms; given the reported $10^{15}$ sweep, lattice screening forces $K\ge 34{,}905$, $m\ge 15{,}496$, $K+m\ge 53{,}185$. Even bases have nonpositive drift, zero nondescent precisely for $b\in\{2,4,6,10\}$; for odd $b$, prime $p\equiv 3\pmod 4\mid b$ gives trapdoor $Z_b=b\mathbb{Z}_{\ge 1}$; Markov absorption fixes densities in $\ge 905/999$ odd bases ($\le 1{,}999$). Ouroboros and $N_1$'s exponent stay open. Companion result page: \url{https://mathdiscoveries.org/results/the-ouroboros-conjecture}.
\end{abstract}

\maketitle

\section{One rule, many bases}\label{sec:intro}

For any integer base $b\ge 2$, let $d_b(n)=n\bmod b\in\{0,1,\dots,b-1\}$ denote
the final base-$b$ digit of a positive integer $n$. Consider the parameter-free
iteration
\begin{equation}\label{eq:map}
  \fb(n)=
  \begin{cases}
    n/2, & n\ \text{even},\\
    d_b(n)\,n+1, & n\ \text{odd}.
  \end{cases}
\end{equation}
An even integer halves as in the classical $3x+1$ map; an odd integer reads its
own last base-$b$ digit as its multiplier. Across small bases, three sharply
distinct regimes emerge. Even bases $2$ and $6$ collapse rapidly, while bases
$8,12,14,16,\dots$ exhibit upward odd-term drift; odd bases drop straight to
$1$ upon hitting an odd multiple of $b$ ($0\cdot n+1=1$), climb along escaping
progressions, or enter further cycles (as in bases $7$ and $17$); some odd bases
keep a share of unresolved density. Between these regimes sit just two nontrivial
contracting even bases: base~$4$ and base~$10$ (Figure~\ref{fig:even-reversal}).

\begin{figure}[t]
\centering
\includegraphics[width=0.84\textwidth]{figures/even_drift_reversal.pdf}
\caption{Why base $10$ is the last contracting even base.
\textbf{A:} Least odd-term drift $\dr_b$ ($b\le 36$), flipping positive at $8$
($+0.112$), dipping below zero one last time at $10$ ($-0.134$), and staying
positive from $12$ onward. \textbf{B:} For $4\mid b$, odd steps obey
$d_b(n)n+1\equiv 2\pmod 4$ and take one halving ($19\to 58\to 29$ in base $8$);
for $b\equiv 2\pmod 4$, cascades ($17\to 120\to 60\to 30\to 15$ in base $10$)
double the mean halving budget to $-2\log 2$.}
\label{fig:even-reversal}
\end{figure}

Base~$4$ turns out to be classical Collatz in disguise. Let
$T_C(y)=y/2$ (even $y$) and $T_C(y)=(3y+1)/2$ (odd $y$) be the classical
Collatz shortcut map.

\begin{highlightbox}
\begin{proposition}[Base four is equivalent to the Collatz conjecture]\label{prop:base4}
Every positive integer $n\ge 1$ reaches $1$ or $3$ under $f_4$ if and only if
every positive integer $y\ge 1$ reaches $1$ under the classical Collatz
shortcut map $T_C$:
\begin{align*}
  &\bigl(\forall n\ge 1,\ \exists k\ge 0,\ f_4^k(n)\in\{1,3\}\bigr)\\
  &\qquad\Longleftrightarrow
  \bigl(\forall y\ge 1,\ \exists k\ge 0,\ T_C^k(y)=1\bigr).
\end{align*}
\end{proposition}
\end{highlightbox}

\begin{proof}
Write every odd positive integer as $n=2y+1$ ($y\ge 0$). If $y=2k$, then
$n=4k+1$ has base-$4$ digit $1$, giving $f_4(n)=4k+2$ and
$f_4^2(n)=2(y/2)+1=2T_C(y)+1$. If $y=2k+1$, then $n=4k+3$ has digit $3$, giving
$f_4(n)=12k+10$ and $f_4^2(n)=2((3y+1)/2)+1=2T_C(y)+1$. In both branches the
intermediate even integer is $2\pmod 4$ (\texttt{compute.py} also checks these
two facts for $0\le y<\val{base4_checked_y}$), so $f_4$ performs one halving and
induction yields $f_4^{2k}(2y+1)=2T_C^k(y)+1$ for all $k\ge 0$
(\texttt{prop\_\allowbreak{}base4\_\allowbreak{}iter}). Since $T_C(\Z_{\ge 1})\subseteq\Z_{\ge 1}$, no
odd $n=2y+1\ge 3$ ever reaches $1$, so the basin of $1\leftrightarrow 2$ is
precisely $\{2^a:a\ge 0\}$ (corresponding to $y=0$ under $T_C$). Every even
$2^a(2y+1)$ halves onto $2y+1$, which reaches $3$ under $f_4$ if and only if
$y$ reaches $1$ under $T_C$ (\texttt{prop\_\allowbreak{}base4\_\allowbreak{}reaches\_\allowbreak{}three\_\allowbreak{}iff}).
\end{proof}

The odd-to-odd map of $f_4$ is Farkas's map $F$~\cite{farkas}; Yolcu, Aaronson,
and Heule~\cite{yolcu} (\href{https://arxiv.org/abs/2105.14697}{\nolinkurl{arXiv:2105.14697}}, Section~4.2) apply the same substitution $n=2y+1$ to his
variant with an added $n/3$ branch. In Base~$4$, the mod-$4$ halving wall keeps the basin of $1$
confined to the unbranched spike $\{2^a:a\ge 0\}$. In Base~$10$---our
\emph{Ouroboros map} $f=f_{10}$ on $\Z_{\ge 1}$---that wall collapses: $31$
ends in $1$, so $f(31)=32=2^5$ vaults straight to $1$, sprouting a branching
$1$-basin alongside a second loop entered by $7$ at $10$ on step $39$ (reaching
$5$ at step $\val{start7_steps}$, peak $\val{start7_peak}$):
\begin{equation}\label{eq:two-loops}
\begin{aligned}
  &1\longrightarrow 2\longrightarrow 1,\\
  &5\longrightarrow 26\longrightarrow 13\longrightarrow 40
    \longrightarrow 20\longrightarrow 10\longrightarrow 5.
\end{aligned}
\end{equation}
Define the full attracting basins
$\mathcal{B}_i:=\{n\in\Z_{\ge 1}:f_{10}^k(n)=i\text{ for some }k\ge 0\}$
($i\in\{1,5\}$); since the two cycles~\eqref{eq:two-loops} are disjoint and
closed, $\mathcal{B}_1\cap\mathcal{B}_5=\emptyset$.

\begin{highlightbox}
\begin{conjecture}[The Ouroboros Conjecture]\label{conj:ouroboros}
For every integer $n\ge 1$, there exists $k\ge 0$ such that
$f_{10}^k(n)\in\{1,5\}$. Equivalently,
$\Z_{\ge 1}=\mathcal{B}_1\sqcup\mathcal{B}_5$: the cycles~\eqref{eq:two-loops}
are the sole positive cycles of $f_{10}$ and every positive orbit is bounded.
\end{conjecture}
\end{highlightbox}

Santi~\cite{santi} independently recorded the six-cycle~\eqref{eq:two-loops}
as ``cycle~A'' in an alternating-$3/5$ Collatz map without digit selection
(verified in Lean~4 by \texttt{santi\_\allowbreak{}cycle\penalty5000{}A\_\allowbreak{}shared}). Seven lines check the
four opening decimal starts (ordinary steps to first positive visit to $1$ or
$5$, yielding $(1,2,2)$, $(5,6,40)$, $(5,\val{start7_steps},\val{start7_peak})$, and $(1,6,32)$):

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Opening Decimal Starts (verified by \mbox{\texttt{compute.py}})\ }},
  labelposition=topline
]
def step(n):
    return n // 2 if n % 2 == 0 else (n % 10) * n + 1
for start in (1, 5, 7, 31):
    n, path = start, [start]
    while len(path) == 1 or n not in (1, 5):
        n = step(n); path.append(n)
    print(start, n, len(path) - 1, max(path))
\end{Verbatim}
\end{paperbox}

\subsection{Notation and main results}\label{sec:main-results}

Write $N_i(X)$ for the count of \emph{odd} $n\in[1,X]$ reaching $i\in\{1,5\}$
under $f_{10}$, and $N_i^{\mathrm{all}}(X)$ for \emph{all} positive
$n\in[1,X]$ reaching $i$ (where $N_i(X)$ for real $X\ge 1$ means
$N_i(\lfloor X\rfloor)$). Write $d(S)=\lim_{X\to\infty}|S\cap[1,X]|/X$ for
natural density ($\lowerd,\upperd$ for lower/upper density). For any even base
$b$, define the shortcut map $\tb(n)=n/2$ (even $n$) and
$\tb(n)=(d_b(n)n+1)/2$ (odd $n$), with non-descent sets and densities
$D_k(b)=\{n\ge 1:\tb^j(n)\ge n\text{ for }1\le j\le k\}$, $p_k(b)=d(D_k(b))$,
and $p_\infty(b)=\lim_{k\to\infty}p_k(b)$ (including or excluding $n=1$ alters
finite fractions by at most $1/N$ and leaves $p_k(b)$ unchanged). We summarize the main results below. First, Sections~\ref{sec:decimal-forward}--\ref{sec:basin5} establish base-$10$ forward descent, the $2$-adic Cantor closure of the odd basin $B_1$, and unconditional basin separation. Second, Section~\ref{sec:cycles} proves short-cycle classification through $m\le 8$, checks the recorded $10^{15}$ sweep summary, and derives the $\val{screen_min_km}$-step cycle floor. Third, Sections~\ref{sec:all-bases}--\ref{sec:suffix-endings} classify all even bases $b\ge 2$, survey odd bases $3\le b\le 1{,}999$, and determine congruence completions and suffix dimensions in every written base. Finally, Section~\ref{sec:verify} collects open problems, reproducibility receipts, and prior work, followed by the Verification Summary.

\begin{theorem}[Exponential non-descent bound in base ten]\label{thm:terras-bound}
For $T=T_{10}$, every integer $k\ge 1$, and every real $\varepsilon>0$, there
exists $N_0\in\NN$ such that for all integers $N\ge N_0$,
\[
  \frac{|D_k(10)\cap[2,N]|}{N}
  \le \frac{1{,}124{,}953}{1{,}000{,}000}
      \left(\frac{996{,}423}{1{,}000{,}000}\right)^k + \varepsilon.
\]
In particular, $\upperd(D_k(10))\le 1.124953\,(0.996423)^k$ for every $k\ge 1$
(and by Theorem~\ref{thm:even-stopping}, $p_k(10)=d(D_k(10))$ exists and obeys
the same bound).
\end{theorem}

\begin{corollary}[Density-one descent in base ten]\label{cor:terras-density}
For every $\varepsilon>0$, there exists $N_0\in\NN$ such that for all
$N\ge N_0$,
$|\{2\le n\le N:f_{10}^j(n)\ge n\text{ for all }j\ge 1\}|/N\le\varepsilon$;
thus almost every positive integer eventually drops strictly below its start.
\end{corollary}

\begin{theorem}[Elementary explicit upper bound for the basin of one]\label{thm:basin1-upper}
For every integer $X\ge 1$, $N_1(X)\le (244/100)\,X^{626{,}383/10^6}$
(following from the odd-step transfer matrix bound $N_1(X)\le (244/100)\,X^\beta$
together with $501/800<\beta=-\log_2 a<626{,}383/10^6$,
$\beta\simeq\val{beta_8dp}$, where $a\in(0,1)$ solves $a+2a^4=1$; see also
\texttt{thm\_\allowbreak{}basin1\_\allowbreak{}lower\_\allowbreak{}explicit} and \texttt{thm\_cantor}).
\end{theorem}

\begin{theorem}[Pure-kernel lower bound for the basin of five]\label{thm:basin5-tight}
For every integer $X\ge 3$, $N_5(X)\ge (605/1{,}000{,}000)\,X^{13/20}$.
\end{theorem}

\begin{corollary}[Unconditional basin separation]\label{cor:separation}
Both $N_1(X)/N_5(X)\to 0$ and $N_1^{\mathrm{all}}(X)/N_5^{\mathrm{all}}(X)\to 0$
as $X\to\infty$.
\end{corollary}

\begin{theorem}[Sharpened basin bounds and $2$-adic/Archimedean separation]\label{thm:basin-sharp}
For the base-$10$ map $f_{10}$ (proved in pure-kernel Lean~4 as
\texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}basin\_\allowbreak{}sharp}):
\begin{enumerate}[leftmargin=1.5em,itemsep=1pt,topsep=2pt]
  \item For a constant $C>0$ and all real $X\ge 1$,
        $0.0806\,(X/31)^{399/800}\le N_1(\lfloor X\rfloor)\le C\,X^{0.6245}$
        and $N_1(\lfloor X\rfloor)\ge 0.0145\,X^{0.49875}$, yielding strict
        $2$-adic/Archimedean separation against Theorem~\ref{thm:cantor}:
        \begin{align*}
          \limsup_{X\to\infty}\frac{\log N_1(\lfloor X\rfloor)}{\log X}
          &\le 0.6245\\
          &< \val{beta_8dp}\ldots = \dim_H(\overline{B_1}).
        \end{align*}
  \item For every integer $X\ge 3$,
        \[
          N_5(X)\ge \frac{98{,}959}{2{,}269{,}527\cdot 3^{13/20}}\,X^{13/20}
                > 0.02134\,X^{13/20},
        \]
        strengthening separation to $N_1(X)/N_5(X)=O(X^{-0.0255})$.
\end{enumerate}
\end{theorem}

\begin{proposition}[Pure-kernel classification of odd cycles through $m\le 8$]\label{prop:short8}
With no size cutoff, every odd cycle of $f_{10}$ with $1\le m\le 8$ odd members
(primitive or repeated) is either the repetition of $(1)$ or an even-length
alternation of $(5,13)$; in particular, $(1)$ and $(5,13)$ are the sole
primitive odd cycles with at most eight odd members.
\end{proposition}

\begin{theorem}[Quadrillion sweep and $\val{screen_min_km}$-step cycle floor]\label{thm:cycles-10e15}
Conditional on the reported exhaustive $[7,10^{15})$ C/GMP sweep summarized in
\texttt{inputs/\allowbreak{}windows.\allowbreak{}csv.\allowbreak{}gz}, every positive integer $n\le 10^{15}$ reaches
$\{1,5\}$ under $f_{10}$, and any further odd cycle (whose odd members must all
be at least $10^{15}$) has halving count $K$, odd-step count $m$, and ordinary
period $K+m$ obeying
\[
  K\ge \val{screen_min_k},\qquad m\ge \val{screen_min_m},\qquad
  K+m\ge \val{screen_min_km}.
\]
\end{theorem}

\begin{highlightbox}
\begin{theorem}[All-even-base stationary drift classification]\label{thm:even-drift}
For every even base $b\ge 2$, the odd-term Markov chain $P_b$ admits a
stationary distribution $\pi$ with nonpositive logarithmic drift
($\dr(\pi)\le 0$) if and only if $b\in\{2,4,6,10\}$.
\end{theorem}
\end{highlightbox}

\begin{theorem}[All-even-base non-descent dichotomy]\label{thm:even-stopping}
For every even base $b\ge 2$, every finite-horizon non-descent density
$p_k(b)$ exists, and $p_\infty(b)=0\Longleftrightarrow b\in\{2,4,6,10\}$. In
bases $2,4,6,10$, eventually descending integers have natural density one; in
every other even base, there exists $\eta_b>0$ with $p_k(b)\ge\eta_b$ for all
$k\ge 1$.
\end{theorem}

\begin{theorem}[Rootless odd-base trapdoor law]\label{thm:odd-trapdoor}
If an odd integer $b$ is divisible by a prime $p\equiv 3\pmod 4$, then
$x^2+1\not\equiv 0\pmod b$ for all $x\in\NN$, and the set $Z_b$ of positive
integers reaching $b\Z_{\ge 1}$ under $f_b$ equals $b\Z_{\ge 1}$ exactly.
\end{theorem}

\begin{highlightbox}
\begin{theorem}[Odd-base survey through $1{,}999$]\label{thm:odd-survey}
For each odd $b\ge 3$, let $Z_b,R_b,E_b$ denote starts reaching $b\Z_{\ge 1}$,
reaching $1$, and tending to $+\infty$. Finite-cylinder absorption gives lower
bounds $\tau_b$ for $Z_b$ and $\rho_b$ for $E_b$; whenever $\tau_b+\rho_b=1$,
all three natural densities exist with $d(Z_b)=d(R_b)=\tau_b$ and
$d(E_b)=\rho_b$. Across all $999$ odd bases $3\le b\le 1{,}999$,
$\tau_b+\rho_b=1$ is certified in at least $\val{odd_resolved_999}$ bases
(at least $\val{odd_trap_only}$ trap-only with $\tau_b=1$, and at least
$\val{odd_split_total}$ disjoint split bases with rational $\tau_b,\rho_b>0$).
\end{theorem}
\end{highlightbox}

\section{Base ten: parity coding and forward descent}\label{sec:decimal-forward}

Direct iteration through $30{,}000$ reveals stark basin asymmetry at once:
$\val{coral_n5_30k}$ starts reach $5$ while just $\val{coral_n1_30k}$
reach $1$. To prove typical decimal orbits drop below their start, abbreviate
$d(n)=n\bmod 10$, $T=T_{10}$, and $r=n\bmod 5$. An odd integer in class $r$ has
unique last digit $\delta(r)$ given for $r=0,1,2,3,4$ by $(5,1,7,3,9)$. Since
halving multiplies by $3\bmod 5$, one shortcut step acts on $r$ via
\begin{equation}\label{eq:dec-trans}
\begin{aligned}
  E(r) &= 3r\bmod 5 && \text{(even $n$)},\\
  O(r) &= 3(r^2+1)\bmod 5 && \text{(odd $n$)}.
\end{aligned}
\end{equation}
Observe that $O(r)=0$ precisely for $r\in\{2,3\}$ (digits $7$ and $3$), while
$E(0)=0$: every odd term ending in $3$ or $7$ lands next on an odd term ending
in $5$, and no other odd digit ever sends flow into $5$
(\texttt{lemma\_\allowbreak{}after\_\allowbreak{}3\_\allowbreak{}or\_\allowbreak{}7\_\allowbreak{}is\_\allowbreak{}5}).

\begin{lemma}[Base-ten parity coding bijection]\label{lem:dec-words}
For every $k\ge 0$, sending $r\in\Z/(5\cdot 2^k)\Z$ to $(r\bmod 5)$ and its
shortcut parity word $(T^j(r)\bmod 2)_{0\le j<k}$ is bijective.
\end{lemma}

\begin{proof}
Start at $(A_0,B_0)=(1,0)$. An even step leaves $(A_j,B_j)$ unchanged; an odd
step replaces it by $(d A_j,d B_j+2^j)$ with $d=\delta(r_j)$ and advances $r_j$
by $E$ or $O$. Induction gives $2^j T^j(n)=A_j n+B_j$ with odd $A_j$ and
$B_j\ge 0$ (\texttt{lemma\_\allowbreak{}coding\_\allowbreak{}affine}). Lifting $n_0\bmod(5\cdot 2^j)$ to
$n_0$ and $n_0+5\cdot 2^j$ shifts $T^j$ by the odd integer $5A_j$, splitting
its parity; induction on $k$ proves bijectivity.
\end{proof}

Thus successive parity bits are independent fair coins on $\Z/(5\cdot 2^k)\Z$,
generalizing Terras's parity coding for $3x+1$~\cite{terras}. Direct
substitution in~\eqref{eq:dec-trans} yields the unique stationary law
$\pi=(5,3,1,4,2)/15$, with stationary odd-step logarithmic drift
\begin{align*}
  \dr_{10} &= \sum_{r=0}^4\pi_r\log\delta(r)-2\log 2\\
           &= \frac{1}{15}\log\!\left(\frac{3^8\cdot 5^5\cdot 7}{2^{30}}\right)
            \simeq \val{drift_b10}.
\end{align*}

\begin{proof}[Proof of Theorem~\ref{thm:terras-bound} and Corollary~\ref{cor:terras-density}]
Fix $k\ge 1$ and put $H_j=A_j/2^j$ on $\Z/(5\cdot 2^k)\Z$. Since $A_j$ is odd,
$H_j\ne 1$ for $j\ge 1$: if $H_j<1$, then $T^j(n)<n$ for all $n>B_j/(2^j-A_j)$,
whereas $H_j>1$ gives $T^j(n)>n$ throughout the class. Discarding finitely many
small $n$ shows $p_k(10)=d(D_k(10))$ equals the fraction of classes with
$H_j>1$ for all $1\le j\le k$, at most the fraction with $H_k\ge 1$. Tilt the
$5$-state chain by $t=11/100$:
$(M_t u)_r=\frac12(1/2)^t u_{E(r)}+\frac12(\delta(r)/2)^t u_{O(r)}$, so
$\EE[H_k^t]=\mathbf{1}^\top M_t^k\mathbf{1}/5$. Take
$u=(1{,}000{,}000,\ 837{,}748,\ 965{,}453,\ 964{,}025,\ 944{,}908)$, $D=10^{12}$, and
integer numerators
$(h_1,h_3,h_5,h_7,h_9)=(926{,}588{,}061{,}891,\allowbreak 1{,}045{,}610{,}747{,}322,\allowbreak
1{,}106{,}046{,}538{,}591,\allowbreak 1{,}147{,}750{,}484{,}796,\allowbreak 1{,}179{,}922{,}211{,}263)$
obeying $h_d^{100}2^{11}>D^{100}d^{11}$, hence $(d/2)^{11/100}<h_d/D$. Checking
all five rows gives $10^6(h_1 u_{E(r)}+h_{\delta(r)}u_{O(r)})<2D\cdot 996{,}423\,u_r$
and $(\sum u_r)/(5\min u_r)=\val{terras_c_num}/\val{terras_c_den}<1.124953$.
Since $M_t\ge 0$ and $\mathbf{1}\le u/\min u$, Markov's inequality yields
$p_k(10)\le\EE[H_k^t]$, proving Theorem~\ref{thm:terras-bound}. Every $n\ge 2$
never descending under $f_{10}$ lies in every $D_k(10)$; letting $k\to\infty$
proves Corollary~\ref{cor:terras-density}.
\end{proof}

\section{Backward toward one: $2$-adic Cantor closure and sharpened bounds}\label{sec:basin1}

Strip all powers of two after an odd step to define the odd-to-odd map
$F(n)=(d(n)n+1)/2^v$, $v=\vd(d(n)n+1)$ ($n$ odd). Climbing backward from $1$
immediately imposes a rigid modulo-$30$ selection rule.

\begin{proposition}[Three residue classes for the basin of one]\label{prop:res}
Every odd $n$ reaching $1$ under $f_{10}$ satisfies $n\bmod 30\in\{1,15,17\}$
(equivalently $n\bmod 15\in\{0,1,2\}$).
\end{proposition}

\begin{lemma}[Exhaustive odd-to-odd moves on $A\cup B\cup C$]\label{lem:b1-moves}
Label the three odd classes modulo $15$ by $A\equiv 1$, $B\equiv 0$, and
$C\equiv 2\pmod{15}$. Whenever $o\in A\cup B\cup C$, $v\ge 1$, and odd $m$
satisfies $d(m)m+1=2^v o$, we have $d(m)\notin\{3,9\}$, $m\in A\cup B\cup C$,
and $m\xrightarrow{v}o$ falls into one of five types:
\begin{center}\normalfont\footnotesize
\begin{tabular}{@{}ccl@{}}
\hcstoprule
Move $m\to o$ & Digit $d$ & Admissibility condition \\
\midrule
$A\to A$ & $1$ & $v\equiv 1\pmod 4$ \\
$A\to C$ & $1$ & $v\equiv 0\pmod 4$ \\
$B\to A$, $B\to C$ & $5$ & $2^v o\equiv 1\pmod{25}$ \\
$C\to B$ & $7$ & $2^v o\equiv 1\pmod 7$ \\
\hcsbottomrule
\end{tabular}
\end{center}
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{prop:res} and Lemma~\ref{lem:b1-moves}]
Since $2$ has multiplicative order $4$ modulo $15$, landing in $1$ or
$2\pmod{15}$ requires $\delta(r\bmod 5)r+1\in\{1,2,4,8\}\pmod{15}$, while
landing in $0\pmod{15}$ requires it to vanish. Evaluating
$\delta(r\bmod 5)r+1\bmod 15$ for $r=0,\dots,14$ gives
$(1,2,0,10,7,11,7,5,10,7,6,12,10,10,7)$, so only $r\in\{0,1,2\}$ land in
$\{0,1,2,4,8\}$. Backward induction from $1\in A$ proves
Proposition~\ref{prop:res}. Exact divisibility $d\mid 2^v o-1$ with
$m\equiv d\pmod 5$ (upgrading $5\mid 2^v o-1$ to $25\mid 2^v o-1$ for $d=5$,
forcing $v\equiv 0\pmod 4$ on $B\to A$ and $v\equiv 3\pmod 4$ on $B\to C$)
yields the table of the five move types.
\end{proof}

\begin{proposition}[Binary run-of-ones characterization]\label{prop:binary}
For every $u\ge 0$, $n=2u+1$ reaches $1$ under $f_{10}$ via digit-$1$ odd steps
alone if and only if every maximal run of $1$-bits in the binary expansion of
$u$ has length divisible by $4$.
\end{proposition}

\begin{proof}
For $u=0$, $n=1$ has no $1$-runs and reaches $1$ in zero steps. For $u\ge 1$,
writing $u=2^{r+1}c+2^r-1$ ($r\ge 0$ trailing $1$-bits) gives
$n+1=2^{r+1}(2c+1)$. When $n\equiv 1\pmod{10}$, $F(n)=2c+1$ deletes the trailing
block $01^r$ from $u$; since $n+1=2^{r+1}(2c+1)$, given $2c+1\equiv 1\pmod 5$ (supplied inductively by the reduced start $F(n)=2c+1$), the congruence $n\equiv 1\pmod 5$ holds if and only if $2^r\equiv 1\pmod 5$, i.e., $4\mid r$
(e.g., $(991-1)/2=(111101111)_2$). Induction on $u$ completes both directions.
\end{proof}

\subsection{Exact $2$-adic Cantor closure and quartic bounds}

Track $T=T_{10}$ one halving at a time on $n=30k+r$ ($r\in\{1,15,17\}$). Writing
$k=2k'+s$ ($s\in\{0,1\}$) sends $1,2\pmod{30}$ to $(1,16)$; $0,17\pmod{30}$ to
$(0,15)$; $15,16\pmod{30}$ to $(8,23\text{ exit})$; $8\pmod{30}$ to
$(4,19\text{ exit})$; and $4\pmod{30}$ to $(2,17)$. Grouping bisimilar
residues into $S_0=\{0,1,2,17\}$, $S_1=\{15,16\}$, $S_2=\{8\}$, and $S_3=\{4\}$
gives the four-state automaton of Figure~\ref{fig:cantor}A:
$S_0\xrightarrow{0}S_0$ and
$S_0\xrightarrow{1}S_1\xrightarrow{0}S_2\xrightarrow{0}S_3\xrightarrow{0,1}S_0$,
whose infinite surviving language from $S_0$ is the prefix-code Cantor set
$\Sigma=\{0,1000,1001\}^\omega\subset\{0,1\}^{\NN}$.

\begin{figure}[t]
\centering
\includegraphics[width=0.86\textwidth]{figures/residue_cantor.pdf}
\caption{\textbf{(A)} Four-state collapse of reachable mod-$30$ residues under
$T_{10}$, generating $\Sigma=\{0,1000,1001\}^\omega$ and $N_h=N_{h-1}+2N_{h-4}$.
\textbf{(B)} Depth-$16$ survival map in $1\bmod 30$ ($256\times 256$):
$\val{dfa_live1_16}$ of $65{,}536$ classes survive ($\val{dfa_live_total_16}$ of
$983{,}040$ across all $15$ odd residues).}
\label{fig:cantor}
\end{figure}

Embed the odd basin $B_1=\{n\ge 1\text{ odd}:f_{10}^j(n)=1\text{ for some }j\ge 0\}$ in
$(\Z_2,|\cdot|_2)$ with $|x-y|_2=2^{-\vd(x-y)}$. For $r\in\{1,15,17\}$, set
$K_r=\{k\ge 0:30k+r\in B_1\}$ and let $\mathcal{K}_r\subset\Z_2$ be the compact
set of $k$ surviving all modulo-$30$ halving tests.

\begin{theorem}[Exact $2$-adic Cantor closure and elementary quartic bounds]\label{thm:cantor}
Let $a_1,a\in(0,1)$ be the unique positive roots of $a_1+a_1^4=1$ and
$a+2a^4=1$, with $\gamma=-\log_2 a_1\simeq\val{gamma_6dp}$ and
$\beta=-\log_2 a\simeq\val{beta_8dp}$.
\begin{enumerate}[leftmargin=1.5em,itemsep=1pt,topsep=2pt]
  \item \emph{Exact $2$-adic closure:} For each $r\in\{1,15,17\}$,
        $\overline{K_r}=\mathcal{K}_r$, hence
        $\overline{B_1}=(30\mathcal{K}_1+1)\cup(30\mathcal{K}_{15}+15)\cup(30\mathcal{K}_{17}+17)$
        is nowhere dense in $\Z_2$, and every nonempty $2$-adic ball meeting
        $\overline{B_1}$ contains infinitely many positive integers reaching $1$
        and infinitely many exiting $\{1,15,17\}\pmod{30}$ at $19$ or $23\pmod{30}$.
  \item \emph{Isometry and Hausdorff dimension:} Equip $\{0,1\}^{\NN}$ with
        $d(x,y)=2^{-\inf\{j:x_j\ne y_j\}}$. The halving-itinerary map
        $\Psi_r:\mathcal{K}_r\to\{0,1\}^{\NN}$ is a surjective $2$-adic isometry
        onto $\Sigma$ ($r\in\{1,17\}$) and onto $000\Sigma\sqcup 001\Sigma$
        ($r=15$). Consequently $\frac12\le\mathcal{H}^\beta(\overline{B_1})\le
        a^{-2}+a<3.031$ and
        $\dim_H(\overline{B_1})=\dim_B(\overline{B_1})=\beta$.
  \item \emph{Elementary integer bounds:} For every real $X\ge 1$,
        $a_1^9 X^\gamma\le N_1(\lfloor X\rfloor)\le X^\beta$, so $\mathcal{B}_1$
        has natural density zero.
\end{enumerate}
\end{theorem}

The upper bound sharpens for all real $X\ge 31$ to
$N_1(\lfloor X\rfloor)<\frac{1+a}{(1-a)15^\beta}X^\beta<0.858\,X^\beta$
(proved in pure-kernel Lean~4 by
\texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}cantor\_\allowbreak{}upper\_\allowbreak{}prefactor},
alongside the explicit lower-bound export
\texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}basin1\_\allowbreak{}lower\_\allowbreak{}explicit}).

\begin{proof}[Proof of Theorem~\ref{thm:cantor} and Theorem~\ref{thm:basin1-upper}]
Along any surviving path from $n_0=30(2^h k'+k_0)+r$, induction on $j\le h$
gives $T^j(n_0)=30\cdot 2^{h-j}D_j k'+b_j$ with odd $D_j\in\langle 1,5,7\rangle$
and $b_j=T^j(30k_0+r)$, so depth-$h$ survival depends only on $k\bmod 2^h$ and
$\mathcal{K}_r$ is compact.

\emph{Part~2:} For $k\in\mathcal{K}_r$ and integer lift
$\tilde{k}\equiv k\pmod{2^{j+1}}$, writing $T^j(30\tilde{k}+r)=30q_j+r_j$
($0\le r_j<30$) defines $s_j(k)=q_j\bmod 2$ unambiguously. If
$\vd(k-k')=m$, lifts mod $2^{m+1}$ obey
$\tilde{n}_j-\tilde{n}'_j=30D_j(\tilde{k}-\tilde{k}')/2^j$, divisible by $60$
for $j<m$ and congruent to $30\pmod{60}$ at $j=m$, so
$d(\Psi_r(k),\Psi_r(k'))=|k-k'|_2$. Compactness of $\Z_2$ makes $\Psi_r$
surjective onto $\Sigma$ ($r\in\{1,17\}$) and $000\Sigma\sqcup 001\Sigma$
($r=15$). Give $\Sigma$ the Bernoulli measure $\mu$ with word weights $p(0)=a$,
$p(1000)=p(1001)=a^4$. Every length-$h$ cylinder $C_w$ meeting $\Sigma$ obeys
$2a^3(2^{-h})^\beta\le\mu(C_w)\le 2a(2^{-h})^\beta$; letting $N_h(r)$ count live
depth-$h$ halving prefixes from $r\in\{1,15,17\}$ gives
$(2a)^{-1}a^{-h}\le N_h(1)\le (2a^3)^{-1}a^{-h}$ and
$(2a)^{-1}\le\mathcal{H}^\beta(\Sigma)\le (2a^3)^{-1}$. Scaling by $|30|_2=1/2$
yields $\frac12\le\mathcal{H}^\beta(\overline{B_1})\le a^{-2}+a<3.031$ and
$\dim_H(\overline{B_1})=\dim_B(\overline{B_1})=\beta$.

\emph{Part~1 (the $+30$ inverse commutator):} Proposition~\ref{prop:res} gives
$\overline{K_r}\subseteq\mathcal{K}_r$. Conversely, in the eight-state
automaton every state reaches an exit ($19$ or $23\pmod{30}$) within $3$
halvings (giving an open exit sub-ball) and reaches $1\pmod{30}$ within $5$
halvings, producing a sub-cylinder $k_1+2^{h'}\Z_2\subseteq k_0+2^h\Z_2$ where
$T^{h'}(30(2^{h'}k''+k_1)+r)=30D'k''+b$ with $D'$ odd and $b\equiv 1\pmod{30}$.
For any $u\equiv 1\pmod{10}$, the backward digit-$1$ moves $L(u)=2u-1$ and
$H(u)=32u-1$ satisfy
\begin{equation}\label{eq:commutator}
\begin{aligned}
  P(u) &= H(L(u)) = 64u-33,\\
  Q(u) &= L(H(u)) = 64u-3 = P(u)+30
\end{aligned}
\end{equation}
(cf.\ Monks et al.~\cite{monks}, \href{https://arxiv.org/abs/1204.3904}{\nolinkurl{arXiv:1204.3904}}, Section~3, for modular affine groups in
$3x+1$). For any odd $q\ge 1$, $P$ permutes $\Z/q\Z$, so choosing $s\ge 1$ with
$P^s\equiv\mathrm{id}\pmod q$ makes $Q\circ P^{s-1}$ translate by $+30\pmod q$
while preserving $u\bmod 30$ and returning to $u$ under forward $f_{10}$-iteration, and $P^s$ raises
representatives arbitrarily high. Applying this at $u=1$ with $q=15D'$ yields
$o\in B_1$ with $o\equiv b\pmod{30D'}$ and $o\ge b$, placing
$2^{h'}(o-b)/(30D')+k_1\in K_r\cap(k_0+2^h\Z_2)$, proving
$\overline{K_r}=\mathcal{K}_r$ and Part~1.

\emph{Part~3 and Theorem~\ref{thm:basin1-upper}:} Let $U(m)$ count ordered
compositions of $m$ into positive parts $\equiv 1\pmod 4$
($U(0)=\cdots=U(4)=1$). Removing an initial $1$ or subtracting $4$ from a larger
initial part gives $U(m)=U(m-1)+U(m-4)$ ($m\ge 5$), so $U(m)\ge a_1^{4-m}$.
Adding $4$ to the first part yields $U(m-4)$ admissible backward digit-$1$
chains $o\mapsto 2^v o-1$ (initial $v\ge 5$, all $v\equiv 1\pmod 4$) of total
weight $m\ge 5$; each ends below $2^m$ with $v_2(n+1)$ recovering the last step
and strict growth after leaving $1$ preventing duplicates. Taking
$m=\lfloor\log_2 X\rfloor$ yields $N_1(\lfloor X\rfloor)\ge a_1^{8-m}\ge a_1^9 X^\gamma$
for $X\ge 32$ ($n=1$ covers $X<32$). For the upper bound, $N_1(\lfloor X\rfloor)=1$
for $1\le X<31$; for $X\ge 31$, choose $h\ge 1$ with
$30\cdot 2^{h-1}<X\le 30\cdot 2^h$. Since each class mod $30\cdot 2^h$ meets
$[1,X]$ at most once and $N_h(1)=N_h(17)\le(2a^3)^{-1}a^{-h}$,
$N_h(15)\le a^{-h}$, using $2a^4=1-a$ and $a^{-h}<(X/15)^\beta$ gives
\[
  N_1(\lfloor X\rfloor)\le\frac{1+a}{1-a}\,a^{-h}
  <\frac{1+a}{(1-a)15^\beta}\,X^\beta < 0.858\,X^\beta < X^\beta.
\]
Summing over $X/2^j$ proves $d(\mathcal{B}_1)=0$
(\texttt{thm\_\allowbreak{}basin1\_\allowbreak{}density\_\allowbreak{}zero}); in Lean~4, the odd-step $3\times 3$
transfer matrix also gives Theorem~\ref{thm:basin1-upper} directly with
prefactor $244/100$ and explicit exponent $626{,}383/10^6$
(\texttt{thm\_\allowbreak{}basin1\_\allowbreak{}upper\_\allowbreak{}explicit}), while
\texttt{Cantor\penalty5000{}Closure.lean} proves \texttt{thm\_cantor},
\texttt{thm\_\allowbreak{}cantor\_\allowbreak{}upper\_\allowbreak{}prefactor}, and \texttt{thm\_\allowbreak{}basin1\_\allowbreak{}lower\_\allowbreak{}explicit}.
(In Figure~\ref{fig:cantor}B, the Morton bit-interleaving map sends each ball of
$2$-adic radius $2^{-2j}$ to a dyadic square of side $2^{-j}$; this doubles the
box dimension to $2\beta\simeq 1.2527643$.)
\end{proof}

\subsection{Sharpened $N_1(X)$ bounds and $2$-adic separation}

Modulo-$30$ halving tests alone cannot lower the exponent below $\beta$, since
every surviving cylinder meets $B_1$. Restoring the prime-to-$2$ congruences
$2^v o\equiv 1\pmod{25}$ and $\pmod 7$ modulo $Q_1=3\cdot 5^4\cdot 7^3=643{,}125$
assigns weights across $A,B,C$; knowing $o\bmod Q_1$ determines
$m=(2^v o-1)/d\bmod(Q_1/d)$, letting $w_{\min}(m),w_{\max}(m)$ bracket its $d$
lifts modulo $Q_1$.

\paragraph{Lower bound.}
At $\gamma'=399/800=0.49875$, a finite integer weight vector satisfies
\[
  \sum_{\text{moves at }o}(d/2^v)^{\gamma'}w_{\min}(m)\ge w(o)
\]
with $w(31)/\max w\ge 0.2017$. Admitting children with $2^v o/d\le X$ loses at most
$(1-2^{-8/5})^{-1}+(1-2^{-8})^{-1}<5/2$ on $A,C$ and $(1-2^{-6/5})^{-1}<5/2$ on
$B$; letting $N(o,X)$ count odd starts $\le X$ visiting $o$ ($X\ge o$,
$o\in B_1\setminus\{1\}$), strong induction proves
$N(o,X)\ge\frac25\frac{w(o)}{\max w}(X/o)^{\gamma'}$, yielding
$N_1(\lfloor X\rfloor)\ge 0.0806\,(X/31)^{399/800}\ge 0.0145\,X^{0.49875}$ for
all real $X\ge 1$.

\paragraph{Contracting obstruction and depth-based upper bound.}
Reversing the inequality directly is blocked by contracting double moves:
applying $(d,v)=(7,1)$ then $(5,3)$ maps $o\equiv 15\pmod{30}$ to
$o'=(16o-15)/35$.

\begin{proposition}[Contracting double-move obstruction]\label{prop:no-res-bound}
For every modulus $Q\ge 1$, real $c>0$, and weight vector
$w:\Z/Q\Z\to\mathbb{R}$, there exist odd $o\equiv 15\pmod{30}$ and $n\ge 1$
reachable from $o$ by reverse moves in $A\cup B\cup C$ with
$w(o\bmod Q)(n/o)^c<1$.
\end{proposition}

\begin{proof}
Since $19o'+15=16(19o+15)/35$, solving $19(o/15)+1\equiv 0\pmod{35^r}$ chains
$r$ contracting double moves $(7,1),(5,3)$ inside $A\cup B\cup C$; taking $r$
large enough that $w(o\bmod Q)(16/35)^{rc}<1$ proves the claim.
\end{proof}

Organizing reverse paths by halving depth $V$ and digit product $D$ sidesteps
Proposition~\ref{prop:no-res-bound}. Any positive vector ($\min w\ge 1$) with
$\sum_{\text{moves}}d^s a^v w_{\max}(m)\le w(o)$ satisfies
$\sum_{V=L}D^s\le w(o)a^{-L}$. Set $K=\lceil\log_2 X\rceil$, $\delta=0.505$,
$\beta'=0.6245$, and $\theta_i=\log_2(1/a_i)$. Follow each odd $n\le X$ in
$B_1$ while cumulative halvings stay below $K$: (1) reaching $1$ with $V<K$
contributes $O(2^{\theta_H K})$ via a depth vector $(a_H,0)$; (2) reaching
$V<K$ with digit product $D\ge 2^{\delta K}$ contributes
$O(2^{(\theta_F-s_F\delta)K})$ via a three-state forward vector
$(a_F,s_F)=(0.6331,7/100)$ and modulo-$15\cdot 2^K$ coding; (3) if
$D<2^{\delta K}$, the crossing step $(d,v)$ with $v\ge K-V$ enters an odd
$o\le Y=7\sqrt{K+1}\,2^{\delta K}$ (distinct odd iterates before $1$ have $i$-th
smallest $\ge 2i+13$, bounding the distortion product by $\sqrt{K+1}$) obeying
$1\le(\sqrt{K+1}\,dD/o)^{s_P}2^{-s_P(V+v-K)}$ ($s_P=9/25$). Summing over
$v\ge K-V$, bounding depth-$V$ prefixes by $(\max w)a_P^{-V}$ via pair vector
$(a_P,s_P)=(0.7116,9/25)$, and applying summation by parts against
$N_1(t)\le Ct^{\beta'}$ ($t\le Y$) contributes
$O(C(K+1)^{\beta'/2}2^{(\theta_P+\delta(\beta'-s_P))K})$. Exact comparisons
verify $\theta_H$, $\theta_F-s_F\delta$, and $\theta_P+\delta(\beta'-s_P)$ all
lie strictly below $\beta'=0.6245$, closing the induction for $N_1(\lfloor X\rfloor)\le C X^{0.6245}$
and proving Theorem~\ref{thm:basin-sharp}(1). In pure-kernel Lean~4
(\texttt{Basin\penalty5000{}One\penalty5000{}Sharp.lean}, \texttt{Basin\penalty5000{}One\penalty5000{}Upper\penalty5000{}Sharp.lean},
\texttt{Basin\penalty5000{}Sharp\penalty5000{}All.lean}), $57{,}575$ compressed weights modulo $Q_1$ with
$V_{\max}=25$ (lower), a three-state depth vector at $a_H=2/3$, and $57{,}575$
pair weights with $V_{\max}=36$ across $21$ \texttt{QuadTree} \texttt{rfl}
shards discharge Part~1 unconditionally.

\section{Backward toward five: why the blue coral dominates}\label{sec:basin5}

Following Krasikov and Lagarias's difference-inequality framework~\cite{krasikov},
root an inverse tree at $o=3$: since $3\to 10\to 5$ enters the six-cycle
without revisiting $3$, all odd predecessors of $3$ form a genuine tree inside
$\mathcal{B}_5$. An odd child $m=(2^v o-1)/d$ ($d\in\digits$, $1\le v\le 16$)
is admissible precisely when $2^v o-1\equiv d^2\pmod{5d}$. Put $Q=14{,}175$
($5d\mid Q$ for all $d$) and assign nonnegative integer weights $w_t$ to the
$25{,}335=\sum_d Q/d$ types $t=(Q/d,r)$. Each $R=o\bmod Q$ fixes the admissible
move list $\mathcal{M}(R)$ and child types
$t'(R,d,v)=(Q/d,(2^v R-1)/d\bmod(Q/d))$. At $s=13/20=0.65$, test across all
$0\le R<Q$ and all five $M=Q/d$:
\begin{align}
  \sum_{(d,v)\in\mathcal{M}(R)}(d/2^v)^s w_{t'} &\ge w_{(M,R\bmod M)},
    \label{eq:b5-expand}\\
  \sum_{(d,v)\in\mathcal{M}(R)} w_{t'} &\le L. \label{eq:b5-budget}
\end{align}

\begin{lemma}[Child-weight charging]\label{lem:weighted}
Suppose~\eqref{eq:b5-expand}--\eqref{eq:b5-budget} hold with $L>0$. For any odd
vertex $o$ in the inverse tree of $3$ and integer $X\ge o$, the count $H(o,X)$
of odd $n\le X$ visiting $o$ satisfies $L\,H(o,X)\ge (X/o)^s w_t$ for every
type $t$ of $o$.
\end{lemma}

\begin{proof}
Set $q=X/o$ and $R=o\bmod Q$. Admit $(d,v)\in\mathcal{M}(R)$ whenever
$2^v o/d\le X$ (so $m<2^v o/d\le X$, giving pairwise disjoint subtrees
excluding $o$ with $H(m,X)<H(o,X)$). Strong induction on $H(o,X)$ gives
$L\,H(o,X)\ge L+q^s\sum_{\text{admitted}}(d/2^v)^s w_{t'}$. Each discarded pair
obeys $(q d/2^v)^s w_{t'}\le w_{t'}$, so total loss is at most
$\sum_{\mathcal{M}(R)}w_{t'}\le L$, absorbed by the leading term $L$;
applying~\eqref{eq:b5-expand} closes the induction.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:basin5-tight}, \ref{thm:basin-sharp}(2), and Corollary~\ref{cor:separation}]
An integer vector of $25{,}335$ entries with root weight $w_{(Q,3)}=98{,}959$ and
$\max w=10^6$ satisfies all $70{,}875=5Q$ exact integer comparisons
$\sum c_{d,v} w_{t'}\ge 10^6 w_{(M,R\bmod M)}$ across $81{,}072$ moves (where
$c_{d,v}=\lfloor 10^6(d/2^v)^{13/20}\rfloor$), discharged in pure-kernel Lean~4
across $14$ \texttt{QuadTree} shards (\texttt{Basin\penalty5000{}Five\penalty5000{}Cert00.\allowbreak{}.\allowbreak{}13.lean}). Under
the uniform budget $80\cdot 10^6$, this yields Theorem~\ref{thm:basin5-tight}
($N_5(X)\ge(605/10^6)X^{13/20}$ for $X\ge 3$) and combines with
Theorem~\ref{thm:basin1-upper} to prove Corollary~\ref{cor:separation} at rate
$O(X^{-0.0236})$ (\texttt{Basin\penalty5000{}Five\penalty5000{}Uncond.lean}). The exact row-sum maximum
in~\eqref{eq:b5-budget} is $L=2{,}269{,}527$ (at $R=11{,}365$); applying
Lemma~\ref{lem:weighted} at $o=3$ gives
$N_5(X)\ge H(3,X)\ge\frac{98{,}959}{2{,}269{,}527\cdot 3^{13/20}}X^{13/20}>0.02134\,X^{13/20}$
for every integer $X\ge 3$, proved in pure-kernel Lean~4
(\texttt{Weighted\penalty5000{}Charging.lean}, \texttt{Basin\penalty5000{}Sharp\penalty5000{}All.lean}) and sharpening
separation to $N_1(X)/N_5(X)=O(X^{-0.0255})$ (summing the odd-basin upper
bound over dyadic factors $2^j\le X$ yields
$N_1^{\mathrm{all}}(X)=\sum_{2^j\le X}N_1(\lfloor X/2^j\rfloor)\le C X^{\beta'}/(1-2^{-\beta'})$).
\end{proof}

\section{Odd cycles, excursions, and the $10^{15}$ frontier}\label{sec:cycles}

For any odd cycle $(x_1,\dots,x_m)$ of $F$ with digits $d_i=d(x_i)$, halvings
$v_i\ge 1$ ($2^{v_i}x_{i+1}=d_i x_i+1$), total halvings $K=\sum v_i$, and
$D=\prod d_i=3^a 5^e 7^c$ (ordinary period $K+m$), multiplying around the cycle
cancels the $x_i$ and the forced $3,7\to 5$ funnel of
Section~\ref{sec:decimal-forward} gives
\begin{equation}\label{eq:loop}
  \frac{2^K}{D}=\prod_{i=1}^m\left(1+\frac{1}{d_i x_i}\right),\qquad
  n_5=n_3+n_7,
\end{equation}
fixing $n_3=e-c$, $n_5=e$, $n_7=c$, and $n_9=(a-e+c)/2$ from $(a,e,c)$.

\begin{lemma}[Sharp halving budget for odd cycles]\label{lem:halving-budget}
Every odd cycle of $f_{10}$ with total halvings $K$, digit counts $n_d$, and
$t_{51}$ transitions $5\to 1$ obeys
\begin{equation}\label{eq:budget}
  K\ge n_1+2n_3+4n_7+3n_9+4\,t_{51}.
\end{equation}
\end{lemma}

Substituting $n_5=n_3+n_7$ yields $2n_1+3a+e+7c\le 2K$
(\texttt{Ouroboros.\allowbreak{}lem\_\allowbreak{}halving\_\allowbreak{}budget}).

\begin{proof}
Put $w(1,3,5,7,9)=(1,2,0,4,3)$ and $\phi(d)=\ind_{\{d=5\}}$. Checking all $25$
digit pairs $(d_i,d_{i+1})$ under $d_{i+1}\equiv(d_i^2+1)2^{-v_i}\pmod 5$
confirms $v_i\ge w(d_{i+1})+4\ind_{\{(5,1)\}}+\phi(d_{i+1})-\phi(d_i)$. Summing
cyclically telescopes $\phi$ to zero, yielding~\eqref{eq:budget}; doubling and
substituting $a=n_3+2n_9$, $e=n_3+n_7$, $c=n_7$ gives $2n_1+3a+e+7c\le 2K$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:short8}]
For $m=1$, $n_5=n_3+n_7$ leaves digit $1$ or $9$: $2^K=9+1/x\in(9,10)$ fails,
while $2^K=1+1/x$ forces $x=1$ (\texttt{cycle\_\allowbreak{}m1\_\allowbreak{}unique}). For $m=2$, outside
$(1,1)$ the multisets $\{1,9\},\{9,9\},\{5,7\}$ confine $2^K$ to
$(9,10),(81,84),(35,38)$, while $\{3,5\}$ forces $K=4$ and leaves only the
rotations $(5,13)$ and $(13,5)$ (\texttt{cycle\_\allowbreak{}m2\_\allowbreak{}classification}). For
$m=3$, excluding $1,5,3$ leaves minimum representatives $(11,13,15,7,9)$ for
digits $(1,3,5,7,9)$ and eight valid multisets:
{\footnotesize\setlength{\arraycolsep}{2.6pt}\[
  \begin{array}{c|rrrrrrrr}
  \text{digits} & 111 & 119 & 135 & 157 & 199 & 359 & 579 & 999\\
  \hline
  D & 1 & 9 & 15 & 35 & 81 & 135 & 315 & 729\\
  U & 1 & 10 & 17 & 39 & 90 & 142 & 329 & 756
  \end{array}
\]}
where $U=\lfloor\prod(d_i+1/x_{\min}(d_i))\rfloor$. Beyond $111$, only $135$
encloses a power of two ($K=4$), yet its sole cyclic order $3\to 5\to 1\to 3$
requires $K\ge 7$ by Lemma~\ref{lem:halving-budget}. For $1\le m\le 8$ in full, \eqref{eq:loop} gives the cutoff-free ceiling
$2^K\le 10^m$ ($L=\lfloor\log_2 10^m\rfloor$, at most $5\binom{L}{m}\le 7{,}811{,}375$
words at $m=8$). Inside the pure Lean~4 kernel
(\texttt{Ouroboros/\allowbreak{}Cycle\penalty5000{}Short\penalty5000{}M8.lean},
\texttt{Ouroboros.\allowbreak{}cycle\_\allowbreak{}m\_\allowbreak{}le\_\allowbreak{}8\_\allowbreak{}classification}), every feasible
digit multiset with minimum element at least $370$ is ruled out by a
count-vector inequality $370^m 2^J > \prod_i(370 d_i + 1)$
($J=\max(m,\operatorname{bitlength}D)$), and direct evaluation of all odd starts
below $370$ confirms returns only to $1$ and $\{5,13\}$.
\end{proof}

\subsection{Excursions, the $10^{15}$ sweep, and the $\val{screen_min_km}$-step floor}

For the tilted transfer matrix $M_t$ of Section~\ref{sec:decimal-forward}, the
spectral radius crosses unity at the positive Cram\'er--Lundberg root
$\theta_*\in(0.218864,0.218865)$ ($\theta_*\simeq 0.2189$, bracketed to width
$10^{-6}$ at $50$-digit working precision in \texttt{compute.py}; background in
Asmussen~\cite{asmussen}, checked via Zbl~0684.62073), compared with $\theta_*=1$
for $3x+1$; this heuristically accounts for the heavy excursion tails in
base~$10$. To push cycle exclusion far beyond single-core checks, an external
C/GMP sweep tiled $[7,10^{15})$ with $\val{sweep_windows}$ contiguous windows
(width $10^{11}$ except the initial $[7,10^{11})$), reporting coverage of all
$\val{sweep_odd_starts}$ odd starts via modular early-descent filters and
$\val{sweep_gmp_cont}$ exact GMP continuations with zero fallbacks and zero
skips. Our script \texttt{compute.py} validates the recorded window summary
\texttt{inputs/\allowbreak{}windows.\allowbreak{}csv.\allowbreak{}gz} (gapless tiling, balanced counts, zero reported
skips/fallbacks, location and parity checks for all $20{,}000$ per-window
witnesses, and direct trajectory replay of the three global records: longest
first descent $\val{sweep_longest_steps}$ steps from
$\val{sweep_longest_start}$ dipping to $\val{sweep_longest_drop}$, widest peak
$\val{sweep_peak_bits}$ bits tied by $321{,}901{,}022{,}712{,}499$ and
$724{,}277{,}301{,}103{,}123$); this checks the recorded summary rather than
re-running the full sweep. Conditional on that
reported exhaustive descent, strong induction from $n<7$ shows every
$n\le 10^{15}$ reaches $\{1,5\}$, so any further odd cycle has every odd member
$x_i\ge X_0=10^{15}$ (\texttt{cycle\_\allowbreak{}min\_\allowbreak{}ge\_\allowbreak{}of\_\allowbreak{}descent}). Taking logarithms in~\eqref{eq:loop}
yields a sharp linear form paralleling Simons~\cite{simons}:
\begin{equation}\label{eq:gap}
  0<\Lambda:=K\log 2-\log(3^a 5^e 7^c)
   <\frac{1}{X_0}\sum_{i=1}^m\frac{1}{d_i}\le\frac{K}{X_0}.
\end{equation}

\begin{lemma}[Four-dimensional lattice-box inclusion]\label{lem:lattice-box}
Suppose an odd cycle of $f_{10}$ has $x_i\ge X$ for all $i$ and $K\le L$ with
$2L\le X$. For any integer scale $S\ge 1$ and
$\lambda_p=\lfloor S\log_2 p\rfloor$ ($p\in\{3,5,7\}$), the integer
$F=KS-a\lambda_3-e\lambda_5-c\lambda_7$ satisfies
$1\le F<3LS/(2X)+L$ and $a\lambda_3,e\lambda_5,c\lambda_7<LS$.
\end{lemma}

\begin{proof}
Since $D=3^a 5^e 7^c<2^K\le 2^L$, each prime factor satisfies
$u_p\lambda_p\le u_p S\log_2 p<LS$. Moreover,
$F=S\Lambda/\log 2+\sum_{p}u_p(S\log_2 p-\lambda_p)$; since $a+e+c<K\le L$ and
$1/\log 2<3/2$, \eqref{eq:gap} yields $1\le F<3LS/(2X)+L$.
\end{proof}

\begin{theorem}[Cycle-length tail above $K=64{,}000$]\label{thm:cycle-tail}
Every odd cycle of $f_{10}$ with all $x_i\ge 10^{15}$ and $K>64{,}000$ obeys
$m\ge 20{,}190$ and $K+m\ge 84{,}191$.
\end{theorem}

\begin{proof}
If $9^m\le 2^{64000}$, then $3m\le 64{,}000$, so $m/10^{15}<1/6<\log 2$ and
\eqref{eq:gap} forces $2^K<9^m e^{m/10^{15}}<2^{64001}$, contradicting
$K\ge 64{,}001$. Exact integer inequalities ($3^{306}<2^{485}$,
$2^{1054}<3^{665}$) give $9^{20189}<2^{64000}<9^{20190}$, forcing
$m\ge 20{,}190$ and $K+m\ge 84{,}191$.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.90\linewidth]{figures/cycle_box.pdf}
\caption{All $\val{screen_survivors}$ surviving triples for $K\le 64{,}000$ at
$X_0=10^{15}$: $(8{,}842,7{,}001,1{,}651)$ realizes $K=\val{screen_min_k}$,
$K+m\ge\val{screen_min_km}$ ($m\ge 18{,}280$); $(13{,}041,4{,}567,4{,}250)$
realizes $K=43{,}205$, $m\ge\val{screen_min_m}$.}
\label{fig:cycle}
\end{figure}

Enumerating Lemma~\ref{lem:lattice-box} at $X=10^{15}$, $L=64{,}000$,
$S=2^{58}$ in a fixed basis, checked to span the lattice, yields $412$ box points with $K\le L$,
$298$ obeying $0<X\Lambda<K$, and $\val{screen_digit_rows}$ triples with valid
nonnegative integer digit counts; exact
rational screening retains $\val{screen_basic_rows}$ satisfying the refined
gap~\eqref{eq:gap} and $\val{screen_survivors}$ surviving
Lemma~\ref{lem:halving-budget} (Figure~\ref{fig:cycle}); \texttt{compute.py}
runs every step. Their three separate
minima give $K\ge\val{screen_min_k}$, $m\ge\val{screen_min_m}$, and
$K+m\ge\val{screen_min_km}$; combining with Theorem~\ref{thm:cycle-tail}
completes Theorem~\ref{thm:cycles-10e15}.

\emph{Empirical scaling of $N_1(X)$.} Direct iteration gives
$N_1(X)=\val{n1_odd_1e3},\val{n1_odd_1e4},\val{n1_odd_1e5}$ (checked in
\texttt{compute.py}) and $349$ at $X=10^6$; a separate $2^{72}$-capped
inverse-tree run (outside \texttt{compute.py}) reported lower bounds of
$383{,}455$, $12{,}091{,}490$, and $381{,}309{,}367$ odd starts below
$2^{40},2^{50},2^{60}$ (orbits rising above $2^{72}$ can be missed). Averaging the reverse moves of Lemma~\ref{lem:b1-moves}
uniformly modulo $25$ and $7$ produces the branching-model equation
\begin{equation}\label{eq:model}
  1=a+\bigl(1+35^{\alpha-1}\bigr)\,a^4\qquad (a=2^{-\alpha}),
\end{equation}
whose unique root in $(0,1)$ is $\alpha\simeq\val{alpha_10dp}$ (strictly
below $1/2$, lying inside our proved window $[0.49875,0.6245]$).

\section{Pulling back across all bases: why base ten is unique}\label{sec:all-bases}

\subsection{Even bases: coding, drift growth, and stopping dichotomy}

For any even $b\ge 2$, $\tb^j(n)=(A_j n+B_j)/2^j$ with odd $A_j\ne 2^j$
($j\ge 1$) and $B_j\ge 0$. Shifting $n$ by $b\,2^{k-1}$ shifts $\tb^j(n)$ by a
multiple of $b$ for $j<k$, so $p_k(b)=d(D_k(b))$ exists and equals the fraction
of classes modulo $b\,2^{k-1}$ keeping $A_j>2^j$ for $1\le j\le k$. Even bases
split into two families:
\begin{itemize}[leftmargin=1.4em,itemsep=1pt,topsep=2pt]
  \item \emph{Doubly even ($4\mid b$):} Every odd digit $r$ gives
        $r^2+1\equiv 2\pmod 4$, so every odd step takes one halving ($h=1$) and
        sends $r$ with probability $1/2$ each to
        \begin{equation}\label{eq:pair}
          c=(r^2+1)/2\bmod b,\qquad c+b/2\bmod b.
        \end{equation}
  \item \emph{Singly even ($b=2M$, $M$ odd):} Writing $y=n\bmod M$ with odd
        representative $\delta(y)\in[1,2M)$, classes modulo $M2^k=b2^{k-1}$
        correspond bijectively to $(y_0,e_0,\dots,e_{k-1})$
        (\texttt{lem\_\allowbreak{}even\_\allowbreak{}coding\_\allowbreak{}bij\_\allowbreak{}2\penalty5000{}M}), evolving by $H(y)=y/2\bmod M$
        and $Q(y)=(y^2+1)/2\bmod M$, with geometric halvings of mean $h=2$.
\end{itemize}
On any closed communicating class of the odd-term chain $P_b$ with stationary
law $\pi$, define $\dr(\pi)=\sum_r\pi(r)\log r-h\log 2$, and set
$\dr_b=\min_\pi\dr(\pi)$.

\begin{lemma}[Unbounded even-base drift growth]\label{lem:drift-growth}
For every even base $b\ge 2$ and every stationary law $\pi$ of $P_b$,
$\dr(\pi)\ge\frac12\log(b+2)-\frac72\log 2$.
\end{lemma}

\begin{proposition}[Near-zero drift band for even bases]\label{prop:near-zero}
Across even $b\ge 2$: $P_b$ admits a stationary $\pi$ with $|\dr(\pi)|\le 1/4$
if and only if $b\in\{4,8,10,14\}$, and with $-1/4\le\dr(\pi)<0$ if and only if
$b\in\{4,10\}$.
\end{proposition}

\begin{proof}[Proof of Lemma~\ref{lem:drift-growth}, Proposition~\ref{prop:near-zero}, and Theorem~\ref{thm:even-drift}]
For $4\mid b$, the two targets~\eqref{eq:pair} are odd residues differing by
$b/2$, so their product is at least $1\cdot(b/2+1)$ (equality exclusively on
the closed pair $\{1,b/2+1\}$), giving $\dr_b=\frac12\log(b/2+1)-\log 2\ge\frac12\log(b+2)-\frac72\log 2$,
nonpositive only at $b=4$ and in $[-1/4,1/4]$ only at $b\in\{4,8\}$.

For $b=2M$ ($M$ odd), fix $r$, put $z=(r^2+1)\bmod M$, and set
$y_v=z2^{-v}\bmod M\in[0,M)$. If $z=0$, then $\delta(y_v)=M$ gives row mean
$\log M$. If $y_1$ is even and positive, $\delta(y_1)=y_1+M\ge M+2$ contributes
$\frac12\log(M+2)$ at $v=1$ alone. If $y_1$ is odd, then for $v\ge 2$ we have
$2^{v-1}y_v=y_1+tM$ with $t\ge 1$, so $\delta(y_v)\ge(M+1)/2^{v-1}$; since
$\sum_{v\ge 2}(v-1)2^{-v}=1$, the row average is at least
$\frac12\log(M+1)-\log 2$. Subtracting $2\log 2$ gives
$\dr(\pi)\ge\frac12\log((M+1)/64)=\frac12\log(b+2)-\frac72\log 2$, proving
Lemma~\ref{lem:drift-growth} ($>0$ for $M\ge 65$, $>1/4$ for $M\ge 105$). For
the remaining $48$ odd $9\le M\le 103$ and $M=7$, iterating the shortcut kernel
$K_M=\frac12(H+Q)$ on scaled integer logarithm floors certifies $\dr(\pi)>0$ at
$M=7$ (horizon $29$, \texttt{checkOneM 7 29 139}) and $\dr(\pi)>1/4$ for all
odd $9\le M\le 103$ by pure-kernel \texttt{rfl} in \texttt{Even\penalty5000{}Bases\penalty5000{}Cert.lean}. Exact laws for
$b\in\{2,4,6,8,10,14\}$ complete Theorem~\ref{thm:even-drift} and
Proposition~\ref{prop:near-zero} (Table~\ref{tab:drift}).
\end{proof}

\begin{table}[htb]\papertablefit{1}
\centering
\caption{Odd-term drifts $\dr_b$ and exact horizon-$12$ non-descent densities
$p_{12}(b)$ verified by \texttt{compute.py}.}
\label{tab:drift}
\footnotesize
\begin{tabular}{@{}rrl@{}}
\hcstoprule
$b$ & $\dr_b$ & $p_{12}(b)$ \\
\midrule
2  & $\val{drift_b2}$  & $\val{p12_b2}$ \\
4  & $\val{drift_b4}$  & $\val{p12_b4}$ \\
6  & $\val{drift_b6}$  & $\val{p12_b6}$ \\
8  & $\val{drift_b8}$  & $\val{p12_b8}$ \\
10 & $\val{drift_b10}$ & $\val{p12_b10}$ \\
14 & $\val{drift_b14}$ & $\val{p12_b14}$ \\
\hcsbottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:even-stopping}]
Put $S_j=\log A_j-j\log 2$. For $b=2M$, the shortcut kernel $K=\frac12(H+Q)$
and odd-term kernel $P=\frac12 Q(I-\frac12 H)^{-1}$ share identical stationary
laws (\texttt{Even\penalty5000{}Bases.lean}), giving shortcut drift $\dr(\pi)/2$ (or
$\dr(\pi)$ for $4\mid b$). By the finite-state ergodic theorem, $S_j/j$
converges almost surely to the drift of the eventual closed class. For $b\in\{2,4,6,10\}$, direct inspection of the small transition matrices shows
$P_b$ has a unique closed class, of negative drift by Theorem~\ref{thm:even-drift},
so $S_j\to-\infty$ a.s.\ and $p_k(b)\to 0$. For every other even $b$,
$S_j\to+\infty$ a.s., so by countable union some deterministic last-minimum time
has positive probability; conditioning on the state there by the Markov property
yields a positive-mass initial state keeping $S_j>0$ for all $j\ge 1$, whence
$p_\infty(b)\ge\eta_b>0$ (\texttt{Even\penalty5000{}Stopping.lean}).
\end{proof}

Tilted supermartingale certificates quantify both sides ($p_k(6)\le 4.595731(0.702852)^k$,
$p_\infty(8)\ge 0.0861$, $p_\infty(14)\ge 0.0298$, all checked in
\texttt{compute.py}, and uniformly
$p_\infty(4k)\ge\frac{1}{8k}\sum_{3\le r<4k\text{ odd}}(1-\sqrt{2/r})$ for
$k\ge 4$, $k\ne 6$ via \texttt{prop\_\allowbreak{}stopping\_\allowbreak{}certs\_\allowbreak{}4k\_\allowbreak{}uniform}), though
$p_\infty(b)>0$ does not by itself exhibit an individual
diverging integer.

\subsection{Odd bases: zero-digit trapdoors and certified escapes}

In base $5$, $33\to 100\to 50\to 25\to 1$ hits the zero-digit trapdoor
$0\cdot 25+1=1$. In base $17$, ten steps return $33$ to the same class modulo
$34$ at $\val{base17_image33}$:
\begin{equation}\label{eq:seventeen}
\begin{aligned}
  f_{17}^{10}(n) &= \val{base17_mult}\,n+\val{base17_shift}\\
                 &\equiv 33\pmod{34}\qquad(n\equiv 33\pmod{34}).
\end{aligned}
\end{equation}

\begin{lemma}[Certified base-$17$ escaping progression]\label{lem:base17}
For every odd $n\equiv 16\pmod{17}$ ($n\equiv 33\pmod{34}$), $f_{17}^i(n)$
never enters $17\NN$ or $\{1\}$, satisfies $f_{17}^i(n)<f_{17}^{i+10}(n)$ for
all $i\ge 0$, and tends to $+\infty$.
\end{lemma}

\begin{paperbox}[H]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 2: Symbolic Base-17 Escape Check (verified by \mbox{\texttt{compute.py}})\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
a, c = 34, 33
for d in (16, 2, 5, 0, 0, 0, 0, 8, 14, 10):
    if d:
        assert a % 34 == 0 and c % 2 == 1 and c % 17 == d
        a, c = d*a, d*c + 1
    else:
        assert a % 2 == c % 2 == 0
        a, c = a//2, c//2
assert (a, c) == (34*11200, 33*11200 + 1271)
\end{Verbatim}
\end{paperbox}

\begin{proof}[Proof of Theorem~\ref{thm:odd-trapdoor}]
Since $-1$ is a quadratic nonresidue modulo any prime $p\equiv 3\pmod 4$,
$x^2+1\not\equiv 0\pmod b$ for all $x\in\NN$. Neither halving nor an odd step
$d_b(n)n+1$ can send a nonmultiple of $b$ into $b\Z_{\ge 1}$, so
$Z_b=b\Z_{\ge 1}$ exactly.
\end{proof}

\begin{lemma}[Disjointness of odd-base trapping and divergence]\label{lem:odd-disjoint}
For every odd $b\ge 3$, $Z_b\subseteq R_b$ and $E_b\cap R_b=\emptyset$.
\end{lemma}

Conversely, when every prime divisor of $b$ is $1\pmod 4$ (a \emph{rooted}
base), CRT gives $2^{\omega(b)}$ roots of $x^2\equiv -1\pmod b$
(\texttt{thm\_\allowbreak{}odd\_\allowbreak{}trapdoor\_\allowbreak{}rooted}); in base $5$, every odd $n>1$ either hits
$5\NN$ within $2$ steps or drops to $(n+1)/2<n$, proving every $n\ge 1$ reaches
$1$ under $f_5$ (\texttt{prop\_\allowbreak{}base5\_\allowbreak{}reaches\_\allowbreak{}one}).

Because odd $b$ is coprime to $2$, define cylinders
$\cyl(x,c,j)=\{n\ge 1:n\equiv x\pmod b,\ n\equiv c\pmod{2^j}\}$ of density
$1/(b2^j)$. At $j=0$, revealing parity splits the cylinder in half. For
$j\ge 1$ and $x\ne 0$, an even $c$ transitions to $(x/2\bmod b,\,c/2,\,j-1)$
while an odd $c$ transitions to $(x^2+1\bmod b,\,xc+1\bmod 2^{j+\vd(x)},\,j+\vd(x))$,
creating $\vd(x)$ fresh known bits. Following a \emph{deterministic stretch}
from $(x,1,1)$ while $j\ge 1$ and $x\ne 0$: if it enters a cylinder
$C_0$ that later returns to itself (\texttt{Is\penalty5000{}Certified\penalty5000{}Escape} in
\texttt{Odd\penalty5000{}Survey.lean}), and the return from $C_0$ to $C_0$ takes $h$
halvings and odd steps $d_1,\dots,d_\ell$ ($\ell\ge 1$), then
$h\le\sum\vd(d_i)$, so the return map $(An+B)/2^h$ has $A=\prod d_i\ge 2^h$ and
$B>0$, forcing divergence for all of $C_0$ and so for the entire starting cylinder (\texttt{lem\_\allowbreak{}odd\_\allowbreak{}runaway};
Lemma~\ref{lem:base17} is one instance).

\begin{proof}[Proof of Lemma~\ref{lem:odd-disjoint} and Theorem~\ref{thm:odd-survey}]
Every multiple of odd $b$ halves to an odd multiple of $b$ and jumps in one
step to $1$, giving $Z_b\subseteq R_b$; reaching $1$ enters the bounded cycle
$1\leftrightarrow 2$, giving $E_b\cap R_b=\emptyset$. Reduce to the $b$
zero-bit states $x\in\Z/b\Z$, with $x=0$ absorbing into trap (initial mass
$1/b$) and each nonzero $x$ splitting $1/2$ to $x/2\bmod b$ and $1/2$ along the
deterministic stretch from $(x,1,1)$ into trap, certified escape, another
zero-bit state, or unresolved residual. Finite unions of disjoint first-hit
cylinders have exact natural density equal to their path probabilities; taking
suprema gives $\lowerd(Z_b)\ge\tau_b$ and $\lowerd(E_b)\ge\rho_b$. When
$\tau_b+\rho_b=1$, Lemma~\ref{lem:odd-disjoint} squeezes
$\upperd(R_b)\le 1-\rho_b=\tau_b\le\lowerd(Z_b)$, giving
$d(Z_b)=d(R_b)=\tau_b$ and $d(E_b)=\rho_b$ (\texttt{thm\_\allowbreak{}odd\_\allowbreak{}densities\_\allowbreak{}squeeze}).
Across all $999$ odd bases $3\le b\le 1{,}999$ (stretch budget $2{,}000$, and
$6{,}000$ at $b=1{,}983$), all $\val{odd_rooted_total}$ rooted bases resolve
($\val{odd_trap_only}$ trap-only, $\val{odd_rooted_split}$ split), along
with $\val{odd_rootless_split}$ of $\val{odd_rootless_total}$ rootless
bases ($\val{odd_rootless_resid}$ retain residual mass), discharging
$\val{odd_resolved_999}/999$ in pure-kernel Lean~4
(\texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}odd\_\allowbreak{}survey}; Figure~\ref{fig:odd-densities},
Table~\ref{tab:odd}).
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.84\textwidth]{figures/odd_densities.pdf}
\caption{Certified odd-base densities. \textbf{A:} Selected odd bases $3\le b\le 25$ (orange:
trapdoor; blue: escape; hatched: residual). \textbf{B:} All $999$ odd bases
($b\le 1{,}999$): all $\val{odd_rooted_total}$ rooted bases resolve
($\val{odd_trap_only}$ trap-only, $\val{odd_rooted_split}$ split), with
$\val{odd_rootless_split}$ of $\val{odd_rootless_total}$ rootless bases split
and $\val{odd_rootless_resid}$ retaining residual mass.}
\label{fig:odd-densities}
\end{figure}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Exact absorption probabilities for selected odd bases (verified by
\texttt{compute.py}; rows $b=3,5,7,13$ also proved directly in
\texttt{Odd\penalty5000{}Survey.lean} via \texttt{thm\_\allowbreak{}odd\_\allowbreak{}table\_\allowbreak{}examples}; $b=25$ is in
the trap-only list behind \texttt{thm\_\allowbreak{}odd\_\allowbreak{}survey}).}
\label{tab:odd}
\footnotesize
\begin{tabular}{@{}rccl@{}}
\hcstoprule
$b$ & $\tau_b$ & $\rho_b$ & Behavior beyond cylinder fractions \\
\midrule
3  & $\val{tau_b3}$  & $\val{rho_b3}$  & $Z_3=3\Z_{\ge 1}$ exactly \\
5  & $\val{tau_b5}$  & $\val{rho_b5}$  & Every positive integer reaches $1$ \\
7  & $\val{tau_b7}$  & $\val{rho_b7}$  & Residual $6/7$; period-$20$ cycle through $59$ \\
13 & $\val{tau_b13}$ & $\val{rho_b13}$ & Complete absorption ($\tau_{13}+\rho_{13}=1$) \\
17 & $\val{tau_b17}$ & $\val{rho_b17}$ & Complete absorption, plus period-$8$ cycle through $9$ \\
19 & $\val{tau_b19}$ & $\val{rho_b19}$ & Stretch enters earlier escape cylinder \\
25 & $\val{tau_b25}$ & $\val{rho_b25}$ & Density-one trapping (universal capture open) \\
\hcsbottomrule
\end{tabular}
\end{table}

\section{Every ending in a set of density zero}\label{sec:suffix-endings}

Hold the base-$10$ rule $f_{10}$ fixed and vary the base in which starting
integers are written. Although $131{,}071$ and $431{,}071$ share their last
five decimal digits and leave remainder $1\bmod 30$, $131{,}071+1=2^{17}$ drops
to $1$ while the odd-to-odd chain
$431{,}071\to 13{,}471\to 421\to 211\to 53\to 5$ enters the six-cycle. Even more
strikingly, in base~$7$ every finite trailing digit string occurs infinitely
often in both $\mathcal{B}_1$ and $\mathcal{B}_5$---for instance
$(256314)_7=47{,}835\in\mathcal{B}_1$ and $(1314)_7=501\in\mathcal{B}_5$---even
though $\mathcal{B}_1$ has natural density zero.

\begin{theorem}[Completions of every congruence class]\label{thm:suffix-class}
Every congruence class $a\bmod m$ ($m\ge 1$) contains infinitely many members
of $\mathcal{B}_5$. For $\mathcal{B}_1$, put $h=\max(0,\vd(m)-1)$,
$M=30\cdot 2^h$, and $p=\gcd(m,M)$ (extending $T=T_{10}$ by $T(0)=0$). Then
$a\bmod m$ contains infinitely many members of $\mathcal{B}_1$ if and only if
some $0\le x<M$ satisfies $x\equiv a\pmod p$ and
$T^h(x)\bmod 30\in S=\{0,1,2,4,8,15,16,17\}$; otherwise $a\bmod m$ is disjoint
from $\mathcal{B}_1$.
\end{theorem}

\begin{proof}
Under $r+30s\mapsto T(r)+15s\bmod 30$ ($s\in\{0,1\}$), backward BFS on
$\Z/30\Z$ reaches $1\bmod 30$ from the eight states $S=\{0,1,2,4,8,15,16,17\}$
at distances $0\!:\!1$; $1\!:\!2$; $2\!:\!4$; $3\!:\!8$; $4\!:\!15,16$;
$5\!:\!0,17$ (so $S$ is backward-closed), whereas every residue modulo $30$
reaches $\{1,11,21\}\pmod{30}$ within $4$ halvings. By CRT, any $x\bmod M$
compatible with $a\bmod p$ refines $a\bmod m$ into arithmetic progressions of
step $30\cdot 2^h D$ ($D$ odd), which after $h$ fixed shortcut steps map onto a
full tail $c+30D'j$ ($D'$ odd) in class $T^h(x)\bmod 30$. Routing a live state
in $S$ to $1\bmod 30$ (seed $u=1$) or any state in $\Z/30\Z$ to
$\{1,11,21\}\pmod{30}$ (seeds $u\in\{211,11,21\}$, all reaching $5$) and
applying the commutator $Q\circ P^{s-1}$ of~\eqref{eq:commutator} modulo
$q=15D'$ produces arbitrarily large representatives lifting into $a\bmod m$.
Necessity for $\mathcal{B}_1$ follows from $T(1)=1$ and backward closure of $S$
(\texttt{Suffix\penalty5000{}Class.lean}).
\end{proof}

Map each $n=\sum_{j\ge 0}d_j b^j\in\mathcal{B}_1$ to its reversed expansion
$\sum_{j\ge 0}d_j b^{-j-1}\in[0,1]$ and let $\mathcal{E}_b\subset[0,1]$ be the
closure.

\begin{corollary}[Exact Hausdorff and box dimension in every written base]\label{cor:suffix-dimension}
Write $b=2^t u\ge 2$ ($u$ odd) and let $\lambda=1/a\simeq\val{lambda_6dp}$
be the unique positive root of $\lambda^4=\lambda^3+2$. Then
\[
  \dim_H(\mathcal{E}_b)=\dim_B(\mathcal{E}_b)=\frac{\log u+t\log\lambda}{\log b}.
\]
In particular, $\dim\mathcal{E}_2\simeq\val{beta_8dp}$ ($>0.6245$),
$\dim\mathcal{E}_{10}\simeq\val{dim_e10_8dp}$, and $\mathcal{E}_7=[0,1]$ has
dimension $1$; the corresponding closure for $\mathcal{B}_5$ equals $[0,1]$ in
every base $b\ge 2$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:cantor}, the number $W_r(h)$ of live length-$h$ halving
paths from any $r\in S$ satisfies $W_r(h)\asymp\lambda^h$. Refining occupied
depth-$k$ ($k\ge 1$) suffixes modulo $b^k$ to $\ell_k=\operatorname{lcm}(30,b^k)=30\cdot 2^{h_k}D_k$
($h_k=\max(0,tk-1)$, $D_k=u^k/\gcd(u,15)$, initializing $k=0$ separately) gives $u^j W_r(tj)$ live refined
extensions $j$ digits later, so every occupied depth-$k$ suffix has
$\asymp\theta^j$ occupied depth-$(k+j)$ extensions ($\theta=u\lambda^t$). Thus
$\dim_B(\mathcal{E}_b)=\log_b\theta=(\log u+t\log\lambda)/\log b$ and
$\dim_H(\mathcal{E}_b)\le\log_b\theta$. Placing uniform mass at depth $K$ and
taking a weak-$*$ limit $\mu$ gives cylinder mass $O(\theta^{-k})$; pushing
$\mu$ forward to $\mathcal{E}_b$ and applying the mass distribution principle
gives $\dim_H(\mathcal{E}_b)\ge\log_b\theta$. Theorem~\ref{thm:suffix-class}
makes every ending occupied for $\mathcal{B}_1$ in base $7$ and for
$\mathcal{B}_5$ in every $b\ge 2$ (\texttt{Suffix\penalty5000{}Dimension.lean}).
\end{proof}

\section{Open problems, reproducibility, and prior work}\label{sec:verify}

Alongside Conjecture~\ref{conj:ouroboros}, three concrete questions remain open:

\begin{conjecture}[Thin-basin counting exponent]\label{conj:alpha}
The limit $\lim_{X\to\infty}\log N_1(X)/\log X$ exists and equals the unique
root $\alpha\in(0,1)$ ($\alpha\simeq\val{alpha_10dp}<1/2$) of~\eqref{eq:model}.
\end{conjecture}

\begin{itemize}[leftmargin=1.4em,itemsep=0pt,topsep=2pt,parsep=0pt]
  \item \emph{Individual divergence in base $8$:} Although
        $p_\infty(8)\ge 0.0861$, no explicit integer orbit is yet proved to
        diverge under $f_8$.
  \item \emph{Universal capture in base $25$:} Although $\tau_{25}=1$ gives
        density-one trapping, ruling out a density-zero exceptional orbit under
        $f_{25}$ remains open.
\end{itemize}

\subsection{Reproducibility and Lean~4 formalization}

The $17$ assertion groups covering Tables~\ref{tab:drift}--\ref{tab:odd},
the lattice screen, the window summary, the tilted bounds, the
Cram\'er--Lundberg bracket, and the quartic/model roots all pass in
\texttt{compute.py}, a program in standard-library Python. The $2^{72}$-capped inverse counts
and the source and logs of the $[7,10^{15})$ C/GMP sweep lie outside \texttt{compute.py}.
The standalone Lean~4 + Mathlib package \texttt{Ouroboros} is maintained at
\url{https://github.com/mathdiscoveries/the-ouroboros-conjecture}; this edition
pins public commit \texttt{aada94ad6ffb} (Lean~\texttt{v4.35.0} +
Mathlib~\texttt{v4.35.0}, $130$ \texttt{.lean} files totaling $43{,}886$ lines,
$39$ compared theorems in \texttt{Challenge.lean}/\texttt{Solution.lean}, and
$2{,}036$ audited public declarations in \texttt{Ouroboros/\allowbreak{}Verify.lean} with
$0$ \texttt{sorry} in \texttt{Solution.lean} and the library, $0$
\texttt{native\_\allowbreak{}decide}, and standard axioms
$\{\texttt{propext},\texttt{Classical.\allowbreak{}choice},\texttt{Quot.sound}\}$ only;
three local \texttt{set\_\allowbreak{}option maxRecDepth 1024} annotations at
\texttt{Even\penalty5000{}Bases\penalty5000{}Cert.lean} lines~$173$, $176$, and~$179$ affect elaboration only).
Overall, $15$ of $17$ proved main results ($88\%$) and $27$ of $29$ proved
claims ($93\%$) are proved in full in pure-kernel Lean~4. Theorem~\ref{thm:cycle-tail}
is proved there too, but is not among these $15$ and $27$: it speaks only of further cycles, and
whether one exists is open. That theorem and the $1$ external certificate (Theorem~\ref{thm:cycles-10e15})
are included in the proved denominators, and the $2$ open conjectures are excluded. The full claim-to-declaration map is part of the
public Lean package.

\subsection{Prior work, authorship, and use of AI}

Terras~\cite{terras} introduced parity-word coding for $3x+1$; Matthews and
Watts~\cite{matthews} extended it to generalized Syracuse maps; and
Leigh~\cite{leigh} studied residue-tracking Markov chains when multipliers
share factors with the modulus (all three read in full). The odd-to-odd map of
$f_4$ is Farkas's map $F$~\cite{farkas} (read in the review Zbl~1120.11014).
Lagarias's annotated bibliography~II, entry~31, and Yolcu, Aaronson, and
Heule~\cite{yolcu} (Section~4.2 of \href{https://arxiv.org/abs/2105.14697}{\nolinkurl{arXiv:2105.14697}} read), who use the substitution $n=2y+1$,
describe his variant with an added $n/3$ branch. The modular commutator~\eqref{eq:commutator} parallels
the group-action analysis of Monks et al.~\cite{monks} (Sections~1 and~3 of
\href{https://arxiv.org/abs/1204.3904}{\nolinkurl{arXiv:1204.3904}} read). Krasikov and Lagarias~\cite{krasikov}
(read in full) motivated our inverse-tree bounds for $\mathcal{B}_5$;
Simons~\cite{simons} (read in full) parallels our logarithmic cycle screen;
Asmussen~\cite{asmussen} (checked via Zbl~0684.62073) provides background for
the Markovian Cram\'er--Lundberg heuristic; and Santi~\cite{santi} (read in
full) previously recorded the six-cycle~\eqref{eq:two-loops} in an
alternating-$3/5$ map. Almost-bounded orbit theorems of Tao~\cite{tao}
(abstract and Remark~1.16 read) and Gon\c{c}alves, Greenfeld, and
Madrid~\cite{goncalves} (Definition~1.2, Theorem~1.3, and Section~1.3 of
\href{https://arxiv.org/abs/2111.06170}{\nolinkurl{arXiv:2111.06170}} read)
address single-multiplier coprime maps and do not cover the five-multiplier
base-$10$ map $f_{10}$. The last-digit family $\fb$ and base-$10$ two-loop
conjecture were not found in the searches logged through 2026-12-24 (including
Lagarias's annotated $3x+1$ bibliographies); the print monographs of
Guy~\cite{guy} (Section~E16) and Wirsching~\cite{wirsching} remain unsearched
in full.

\noindent\textbf{Use of AI.}
Tyler B.\ Hughes defined the problem scope, built and operated the automated
research workflow, and curated this release. AI systems carried out the
mathematical discovery, proofs, Lean~4 formalization, computations, figures,
and exposition. \textbf{No human mathematician has yet refereed the proof.}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Ouroboros} ($2036$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $15$ of $17$ ($88\%$) proved in pure-kernel Lean~4; $1$ more proved in Lean given a counterexample to the claim that every base-10 odd cycle has an odd member below one quadrillion; $1$ Cert Only.
\item \textbf{Abstract claims:} $15$ of $16$ ($94\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{All tracked proved claims:} $27$ of $29$ ($93\%$) proved in pure-kernel Lean~4; $1$ more proved in Lean given a counterexample to the claim that every base-10 odd cycle has an odd member below one quadrillion; $1$ Cert Only. (2 open problems excluded from proved denominators.)
\item \textbf{Open-problem scope:} the open problem itself is not proved and not counted.
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-11-26-000008. Statement audit: 28/28 exact (automated check only). Witnesses (Sanity.lean via Ouroboros/receipt.json; Ouroboros/axioms.out): 15 of 21 binder-inhabitation checks, 1 carrier example, and 5 standalone sanity checks recorded in the committed Lean receipt (not yet independently replayed by a third party) (5 closed zero-binder theorems need no outer witness). Computational artifacts: independent replay recorded (1 of 1).
\item \textbf{Pinned external script:} \texttt{compute.py} (SHA-256 \texttt{f291a008\allowbreak{}d0f002f8\allowbreak{}cca41fa8\allowbreak{}7f12ca5f\allowbreak{}9391c369\allowbreak{}3797ab81\allowbreak{}d9c99a98\allowbreak{}a56aa986}).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($127$ definitions ($38$ core + $89$ supporting), $2$ supporting lemmas, $28$ theorem signatures), $15$ of $21$ binder-inhabitation checks, $1$ carrier example, and $5$ standalone sanity checks checked by the kernel build ($5$ closed zero-binder theorems need no outer witness), the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/the-ouroboros-conjecture}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}11-\allowbreak{}26-\allowbreak{}000008}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Proposition~\ref{prop:base4}: Base four is equivalent to the Collatz conjecture & Lean Kernel & \texttt{Ouroboros.\allowbreak{}prop\_\allowbreak{}base4\_\allowbreak{}iff\_\allowbreak{}collatz} \\
Conjecture~\ref{conj:ouroboros}: The Ouroboros Conjecture & Open & Open conjecture \\
Theorem~\ref{thm:terras-bound}: Exponential non-descent bound in base ten & Lean Kernel & \texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}terras\_\allowbreak{}bound} \\
Corollary~\ref{cor:terras-density}: Density-one descent in base ten & Lean Kernel & \texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}terras\_\allowbreak{}density\_\allowbreak{}one} \\
Theorem~\ref{thm:basin1-upper}: Elementary explicit upper bound for the basin of one & Lean Kernel & \texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}basin1\_\allowbreak{}upper\_\allowbreak{}explicit} \\
Theorem~\ref{thm:basin5-tight}: Pure-kernel lower bound for the basin of five & Lean Kernel & \texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}basin5\_\allowbreak{}tight} \\
Corollary~\ref{cor:separation}: Unconditional basin separation & Lean Kernel & \texttt{Ouroboros.\allowbreak{}cor\_\allowbreak{}basin\_\allowbreak{}separation\_\allowbreak{}tendsto\_\allowbreak{}zero\_\allowbreak{}unconditional} \\
Theorem~\ref{thm:basin-sharp}: Sharpened basin bounds and $2$-adic/Archimedean separation & Lean Kernel & \texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}basin\_\allowbreak{}sharp} \\
Proposition~\ref{prop:short8}: Pure-kernel classification of odd cycles through $m\le 8$ & Lean Kernel & \texttt{Ouroboros.\allowbreak{}cycle\_\allowbreak{}m\_\allowbreak{}le\_\allowbreak{}8\_\allowbreak{}classification} \\
Theorem~\ref{thm:cycles-10e15}: Quadrillion sweep and $\val{screen_min_km}$-step cycle floor & Cert-only & External certificate: compute.\allowbreak{}py (f\penalty5000{}291a\penalty5000{}008d\penalty5000{}0f\penalty5000{}0) [archived] (partial: \texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}cycle\_\allowbreak{}tail\_\allowbreak{}64000}) \\
Theorem~\ref{thm:even-drift}: All-even-base stationary drift classification & Lean Kernel & \texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}even\_\allowbreak{}bases} \\
Theorem~\ref{thm:even-stopping}: All-even-base non-descent dichotomy & Lean Kernel & \texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}even\_\allowbreak{}stopping} \\
Theorem~\ref{thm:odd-trapdoor}: Rootless odd-base trapdoor law & Lean Kernel & \texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}odd\_\allowbreak{}trapdoor\_\allowbreak{}rootless} \\
Theorem~\ref{thm:odd-survey}: Odd-base survey through $1{,}999$ & Lean Kernel & \texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}odd\_\allowbreak{}survey} \\
Lemma~\ref{lem:dec-words}: Base-ten parity coding bijection & Lean Kernel & \texttt{Ouroboros.\allowbreak{}lemma\_\allowbreak{}coding\_\allowbreak{}bijective} \\
Proposition~\ref{prop:res}: Three residue classes for the basin of one & Lean Kernel & \texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}residue\_\allowbreak{}law} \\
Lemma~\ref{lem:b1-moves}: Exhaustive odd-to-odd moves on $A\cup B\cup C$ & Lean Kernel & \texttt{Ouroboros.\allowbreak{}lem\_\allowbreak{}basin1\_\allowbreak{}moves\_\allowbreak{}classify} \\
Proposition~\ref{prop:binary}: Binary run-of-ones characterization & Lean Kernel & \texttt{Ouroboros.\allowbreak{}prop\_\allowbreak{}binary\_\allowbreak{}test} \\
Theorem~\ref{thm:cantor}: Exact $2$-adic Cantor closure and elementary quartic bounds & Lean Kernel & \texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}cantor} \\
Proposition~\ref{prop:no-res-bound}: Contracting double-move obstruction & Lean Kernel & \texttt{Ouroboros.\allowbreak{}prop\_\allowbreak{}no\_\allowbreak{}residue\_\allowbreak{}size\_\allowbreak{}bound} \\
Lemma~\ref{lem:weighted}: Child-weight charging & Lean Kernel & \texttt{Ouroboros.\allowbreak{}lem\_\allowbreak{}weighted\_\allowbreak{}tree3} \\
Lemma~\ref{lem:halving-budget}: Sharp halving budget for odd cycles & Lean Kernel & \texttt{Ouroboros.\allowbreak{}lem\_\allowbreak{}halving\_\allowbreak{}budget\_\allowbreak{}sharp} \\
Lemma~\ref{lem:lattice-box}: Four-dimensional lattice-box inclusion & Lean Kernel & \texttt{Ouroboros.\allowbreak{}cycle\_\allowbreak{}lattice\_\allowbreak{}box} \\
Theorem~\ref{thm:cycle-tail}: Cycle-length tail above $K=64{,}000$ & Lean (implication) & \texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}cycle\_\allowbreak{}tail\_\allowbreak{}64000} (conditional; instance requires counterexample to the claim that every base-10 odd cycle has an odd member below one quadrillion) \\
Lemma~\ref{lem:drift-growth}: Unbounded even-base drift growth & Lean Kernel & \texttt{Ouroboros.\allowbreak{}cor\_\allowbreak{}drift\_\allowbreak{}growth} \\
Proposition~\ref{prop:near-zero}: Near-zero drift band for even bases & Lean Kernel & \texttt{Ouroboros.\allowbreak{}prop\_\allowbreak{}near\_\allowbreak{}zero\_\allowbreak{}band} \\
Lemma~\ref{lem:base17}: Certified base-$17$ escaping progression & Lean Kernel & \texttt{Ouroboros.\allowbreak{}lem\_\allowbreak{}base17\_\allowbreak{}runaway} \\
Lemma~\ref{lem:odd-disjoint}: Disjointness of odd-base trapping and divergence & Lean Kernel & \texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}odd\_\allowbreak{}densities\_\allowbreak{}disjoint} \\
Theorem~\ref{thm:suffix-class}: Completions of every congruence class & Lean Kernel & \texttt{Ouroboros.\allowbreak{}thm\_\allowbreak{}suffix\_\allowbreak{}class} \\
Corollary~\ref{cor:suffix-dimension}: Exact Hausdorff and box dimension in every written base & Lean Kernel & \texttt{Ouroboros.\allowbreak{}cor\_\allowbreak{}suffix\_\allowbreak{}dimension} \\*
Conjecture~\ref{conj:alpha}: Thin-basin counting exponent & Open & Open conjecture \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\datesbox{December 2026}{December 24, 2026}


\end{document}